\documentclass[11pt,a4paper]{article}

\usepackage[margin=0.96in]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{booktabs,array}
\usepackage{enumitem}
\usepackage{microtype}
\usepackage{placeins}
\usepackage[hidelinks,hypertexnames=false]{hyperref}

\newtheorem{maintheorem}{Theorem}
\newtheorem{maincorollary}{Corollary}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{proposition}[theorem]{Proposition}
\theoremstyle{definition}

\newtheorem{remark}[theorem]{Remark}
\numberwithin{equation}{section}

\newcommand{\Prob}{\mathbb{P}}
\newcommand{\Exp}{\mathbb{E}}
\newcommand{\Var}{\operatorname{Var}}
\newcommand{\bfone}{\mathbf{1}}
\newcommand{\ch}{\mathrm{ch}}
\newcommand{\chiDP}{\chi_{\mathrm{DP}}}
\newcommand{\chif}{\chi_f}
\newcommand{\calA}{\mathcal{A}}
\newcommand{\calC}{\mathcal{C}}

\newcommand{\calF}{\mathcal{F}}
\newcommand{\calN}{\mathcal{N}}
\newcommand{\Z}{\mathbb{Z}}

\title{\textbf{Packing and List Coloring in\\Dense Random Hypergraphs}}

\author{James Kurz\thanks{Independent Researcher. Email: \texttt{james.kurz@gmail.com}. ORCID: \href{https://orcid.org/0009-0005-1784-7675}{0009-0005-1784-7675}. Python verification scripts (\texttt{verify/}) and the Lean~4.37.0 library (\texttt{lean/}) are archived at \url{https://github.com/jameskurz-personal/chromatic-number-random-hypergraphs}.}}

\date{December 2026}

\allowdisplaybreaks
\begin{document}
\maketitle

\begin{abstract}
For fixed $r \ge 3$ and $0 < p < 1$, ordinary and list coloring of a random $r$-uniform hypergraph both require exactly $\lceil n/a\rceil$ colors with high probability whenever $\mu_a \ge 2n a^{500a}$. Here $\mu_s = \binom{n}{s}(1 - p)^{\binom{s}{r}}$ and $a$ is the largest $s$ with $\mu_s \ge 1/\ln\ln n$. The result holds for independent edges and for a uniform choice of $\lfloor p\binom{n}{r}\rfloor$ edges. Every color class must be edge-free. Near the transition, ordinary coloring alone requires more colors if $\ln(\mu_a/n) \le a - 1 - \ln a - \varepsilon$ for fixed $\varepsilon > 0$.

At the packing transition $c := \ln(a\mu_a/n) - a + 1 = 0$, we remove the prior $\ln\ln n$ loss by showing that $c \ge C(\ln n)e^{-a}$ suffices for $\chi = \lceil n/a\rceil$, establish width $n^{1/2 - o(1)}$ across the packing window, refute universal $\chi = F(\nu)$ at $r = 3, p = 1/2$, and determine the second completion threshold $C_b$. As a corollary, $\chi(H) = \lceil \chif(H)\rceil$ holds with high probability on compact subsets of both phase interiors, whereas inside the packing window ($0 < \beta < 1$) we have $\chif(H) = n/a$ while $\chi(H) - \chif(H) = (1 - t_\beta + o(1)) n/a^2$. For correspondence (DP) coloring we prove $\chiDP(H) \ge n/(a - 1 + o(1))$ along every sequence $n \to \infty$, separating $\chiDP$ from $\ch$ and $\chi$ whenever $\mu_a \ge n$.
\end{abstract}

\section{Introduction, Notation, and Main Results}
\label{sec:intro}

For an $r$-uniform hypergraph $H = (V, E)$, a subset $I \subseteq V$ is \emph{independent} if it contains no edge of~$H$, and the \emph{weak chromatic number} $\chi(H)$ is the minimum number of independent colour classes partitioning~$V$. In list colouring, each vertex $v \in V$ receives an arbitrary list $L(v)$ of size~$k$, and the \emph{choice number} $\ch(H)$ is the least~$k$ guaranteeing a proper colouring $f(v) \in L(v)$ for every such list assignment. In correspondence (DP) colouring, introduced by Dvo\v{r}\'ak and Postle and generalized to hypergraphs by Bernshteyn and Kostochka~\cite[Definition~1.10]{BernshteynKostochka2019}, each edge carries a matching of forbidden colour tuples, generalizing list colouring; the corresponding parameter is $\chiDP(H)$, satisfying $\chi(H) \le \ch(H) \le \chiDP(H)$. The \emph{fractional chromatic number} $\chif(H)$ minimizes the total nonnegative weight on independent sets covering every vertex to load at least~$1$.

For dense random graphs $G(n, p)$ ($r = 2$, fixed $p \in (0, 1)$), Bollob\'as~\cite{Bollobas1988} established the leading asymptotic $\chi(G(n, p)) = (1 + o(1)) n / (2\log_b n)$ ($b = 1/(1-p)$), extended to $r$-uniform hypergraphs by Krivelevich and Sudakov~\cite{KrivelevichSudakov1998}, while concentration and anti-concentration of $\chi(G(n, p))$ have been extensively investigated by Shamir and Spencer~\cite{ShamirSpencer1987}, Alon and Krivelevich~\cite{AlonKrivelevich1997}, Heckel~\cite{Heckel2021}, Heckel and Riordan~\cite{HeckelRiordan2023}, and Heckel and Panagiotou~\cite{HeckelPanagiotou2024}. For list and correspondence colouring of random graphs, Wang and Zeng~\cite{WangZeng2026} established $\ch(G(n, p)) = (1 + o(1))\chi(G(n, p))$ across the full range $np \to \infty$, and Chen, Liu, and Yan~\cite{ChenLiuYan2026} obtained the order bound for correspondence colouring of dense random graphs.

In dense random $r$-uniform hypergraphs with $r \ge 3$, the ratio $\mu_{s-1}/\mu_s$ jumps by a power $n^{r-1 + o(1)}$ at the independence cutoff~$a$, creating a sharp two-phase cycle along $\ln n$ that has no analogue for $r = 2$. In this paper we analyze the packing transition, fluctuations, second completion threshold, fractional saturation, list-coloring equality, and adversarial DP-coloring separation for every $r \ge 3$, together with a quantitative list-coloring upper bound for dense random graphs ($r = 2$).

\subsection{Parameters and conventions}

Fix an integer $r \ge 3$ (or $r = 2$ in Section~\ref{sec:graphs}) and $p \in (0, 1)$. All asymptotic notation is as $n \to \infty$, and \emph{whp} means with probability tending to~$1$. Write $H_p := H_r(n, p)$ (each $r$-set included independently with probability~$p$) and $H_m := H_r(n, \lfloor p\binom{n}{r}\rfloor)$ (uniform over hypergraphs with $\lfloor p\binom{n}{r}\rfloor$ edges). Define the deterministic binomial parameters (used in \emph{both} models):
\begin{align}
q &:= 1 - p, & h &:= -\ln q, & L &:= \ln n, & p_s &:= q^{\binom{s}{r}}, \nonumber\\
\mu_s &:= \binom{n}{s} p_s, & a &:= \max\{s : \mu_s \ge 1/\ln L\}, & b &:= a - 1, & x &:= \frac{\ln \mu_a}{L}, \label{eq:params}\\
k &:= \frac{n}{a}, & K &:= \lceil k\rceil, & d &:= \frac{\mu_a}{k}, & \theta &:= ad, \nonumber\\
c &:= \ln d - a + 1, & F(v) &:= \left\lceil \frac{n - v}{b}\right\rceil. \nonumber
\end{align}
Here $k$ need not be an integer. Let $\alpha(H)$ denote the independence number of~$H$, and let $N_a$, $\nu$, and $\nu^*$ denote respectively the count, maximum matching number, and maximum fractional matching number (vertex loads at most~$1$) of the hypergraph of independent $a$-sets of~$H$.

\subsection{Main results}

\begin{maintheorem}[Packing transition, fluctuations, second threshold, and fractional saturation]
\label{thm:cliff}
Fix $r \ge 3$ and $p \in (0, 1)$. In both $H_p$ and $H_m$, the following hold whp along the indicated sequences $n \to \infty$:
\begin{enumerate}[label=\textup{(\alph*)},nosep]
\item \emph{Open phase interiors.} The low phase $0 < x < 1$ and upper phase $1 < x < r - 1$ have logarithmic densities $1/(r - 1)$ and $(r - 2)/(r - 1)$, respectively. On compact subintervals of $0 < x < 1$, we have $\alpha = a$, $\chi = F(\nu)$, and $\chif = (n - \nu^*)/b$ whp. Whenever $\theta \to 0$ and $\mu_a \to \infty$,
\[
\frac{b\chi - n + \Exp\nu}{\sqrt{\mu_a}} \Rightarrow \calN(0, 1) \quad (\text{requiring also } \sqrt{\mu_a}/a \to \infty),
\qquad
\frac{b\chif - n + \Exp\nu^*}{\sqrt{\mu_a}} \Rightarrow \calN(0, 1).
\]
Conversely, this normal scaling fails whenever $\theta \ge c_0 > 0$ at $x = 1 + o(1)$ (and degenerates to~$0$ when $\theta \to \infty$). On $x \ge 1 + \varepsilon$ through the cycle end, $\alpha = a$, $\nu = \lfloor k\rfloor$, $\chi = K$, and $\chif = k$ whp.
\item \emph{Hidden packing window and anti-concentration.} Suppose $x = 1 + o(1)$ and $(\ln d)/a \to \beta \in [-\infty, \infty]$. Define $t_\beta = 0$ for $\beta \le 0$, $t_\beta = 1$ for $\beta \ge 1$, and $J(t_\beta) = \beta$ for $0 < \beta < 1$, where $J(t) := 1 + \frac{1 - t}{t}\ln(1 - t)$. Then $\nu/k \to t_\beta$ in probability and $\chi = k + (1 - t_\beta + o_{\Prob}(1)) k/b$. For every $\beta > 0$, $\chif = k$ whp. For every $0 < \beta < 1$ (and more generally whenever $c \le -\varepsilon$ at $x = 1 + o(1)$), $\chi = F(\nu)$ whp and its fixed-confidence width is $n^{1/2 - o(1)}$ at each~$n$.
\item \emph{Sharp collapse at $c = 0$ (no $\ln\ln n$ loss).} There exists an absolute constant $C > 0$ such that $c \ge C L e^{-a}$ implies $\nu = \lfloor k\rfloor$ and $\chi = K$ whp. Conversely, collapse fails ($\Prob(\chi = K) \to 0$) whenever $c \le 0$, and also whenever $c > 0$ with $cd \le 1/2 - \varepsilon$ for any fixed $\varepsilon > 0$.
\item \emph{Refutation of global $\chi = F(\nu)$ and the second completion threshold.} For $r = 3$, $p = 1/2$, there is an infinite integer sequence with $c \to 0^-$ along which $\chi - F(\nu) \ge (1 - o(1)) k 2^{-a}/b \to \infty$ whp. More generally, when $x = 1 + o(1)$ and $-c = \exp[-(\lambda + o(1))a]$ with $0 < \lambda < 1$, let $y_* \in (0, 1/4)$ be the unique small root of $G(y) := (1 - y)c - (1 - y)\ln(1 - y) - a y\ln y = 0$, and set $C_b := \ln\bigl(\binom{\lfloor n y_*\rfloor - 1}{b - 1} p_b\bigr) - b + 1$. Then $R := n - a\nu = n y_*(1 + O(a^{-4}))$ whp; for any fixed $\varepsilon > 0$, $C_b \ge \varepsilon$ implies $\chi = F(\nu)$ whp while $C_b \le -\varepsilon$ implies $\chi > F(\nu)$ whp. For $r = 3$, $C_b/a^2 \to h/3 - \lambda$, so $\lambda = h/3$ is the separating exponent (and $\chi = F(\nu)$ also holds whp whenever $-c \ge e^{-\lambda a}$ with fixed $\lambda < h/48$). For $r \ge 4$, both $\chi = F(\nu)$ and the fixed-confidence width $n^{1/2 - o(1)}$ extend up to $c \le 0$ and $cd \le 1/2 - \varepsilon$ (and $\chi = F(\nu)$ extends likewise for $r = 3, h > 3$).
\end{enumerate}
\end{maintheorem}

\begin{maincorollary}[Round-up for random hypergraphs]
\label{cor:roundup}
Fix $r \ge 3$ and $0 < p < 1$. In both $H_p$ and $H_m$:
\begin{enumerate}[label=\textup{(\alph*)},nosep]
\item On compact subsets of either phase interior ($0 < x < 1$ or $1 < x < r - 1$), we have $\chi(H) = \lceil \chif(H)\rceil$ whp.
\item In the packing window $x = 1 + o(1)$ with $(\ln d)/a \to \beta \in (0, 1)$, we have $\chif(H) = n/a$ whp while $\chi(H) - \chif(H) = (1 - t_\beta + o_{\Prob}(1)) n/a^2$.
\end{enumerate}
\end{maincorollary}

\begin{maintheorem}[Exact choice number for every $r \ge 3$ and sharp transition bounds]
\label{thm:choice}
Fix $r \ge 3$ and $p \in (0, 1)$. In both $H_p$ and $H_m$:
\begin{enumerate}[label=\textup{(\alph*)},nosep]
\item Whenever $\mu_a \ge 2n a^{500a}$ (in particular along every sequence with $x \ge 1 + \varepsilon$ for fixed $\varepsilon > 0$, through the cycle end), we have
\[
\ch(H) = \chi(H) = K = \lceil n/a\rceil \qquad \text{whp},
\]
simultaneously over all arbitrary list assignments of size~$K$ (from unrestricted palettes of up to $nK$ colours).
\item Near the transition ($x(n) \to 1$), ordinary coloring alone requires more than $K$ colors: for any fixed $\varepsilon > 0$, whenever $\ln(\mu_a/n) \le a - 1 - \ln a - \varepsilon$ (for instance along integer crossing sequences with $\mu_a \sim 2n$), we have $\chi(H) > K$ whp. In particular, the transition for $\ch = \chi = K$ lies between $e^{(1 - o(1))a}$ and $2a^{500a}$ in $\mu_a/n$ (note that $\chi(H) > K$ alone does not imply $\ch(H) \neq \chi(H)$).
\end{enumerate}
\end{maintheorem}

\begin{maintheorem}[Adversarial DP-colouring separation for every $r \ge 3$]
\label{thm:dp}
Fix $r \ge 3$ and $p \in (0, 1)$, and set $m := \lceil a / \sqrt{\ln a}\rceil$. In both $H_p$ and $H_m$:
\begin{enumerate}[label=\textup{(\alph*)},nosep]
\item Along \emph{every} sequence $n \to \infty$ (including up to the upper reset $x = r - 1 + o(1)$), there exists whp a $k$-fold DP-cover of $H$ (in the sense of Bernshteyn and Kostochka~\cite[Definition~1.10]{BernshteynKostochka2019}) proving
\[
\chiDP(H) \ge \frac{n}{a - 1 + 1/m} - m = \frac{n}{a - 1 + o(1)}.
\]
\item Wherever $\chi(H) = K$ holds whp (in particular throughout the range $\mu_a \ge 2n a^{500a}$ of Theorem~\ref{thm:choice}, including $x \ge 1 + \varepsilon$),
\[
\chiDP(H) - \chi(H) = \chiDP(H) - \ch(H) \ge \bigl(1 - o(1)\bigr)\frac{n}{a^2} \qquad \text{whp},
\]
refuting universal exact equality $\chiDP = \chi$ across the upper phase (including $r \ge 5, x \ge 2$).
\item Uniformly along every sequence with moving $x \ge 1$ (i.e.\ $\mu_a \ge n$, including sequences where $\chi > K$),
\[
\chiDP(H) - \ch(H) \ge \bigl(1 - o(1)\bigr)\frac{n \ln a}{a^3} \qquad \text{whp}.
\]
\end{enumerate}
\end{maintheorem}

\begin{table}[htbp]
\centering
\caption{Summary of the three main hypergraph theorems ($r \ge 3$) and the complementary graph bound ($r = 2$).}
\label{tab:summary}
\small
\begin{tabular}{@{} >{\raggedright\arraybackslash}p{0.23\textwidth} >{\raggedright\arraybackslash}p{0.37\textwidth} >{\raggedright\arraybackslash}p{0.34\textwidth} @{}}
\toprule
\textbf{Regime / Parameter} & \textbf{Result (both $H_p$ and $H_m$)} & \textbf{Key Mechanism} \\
\midrule
$r \ge 3$, $0 < x < 1$ and $x = 1 + o(1)$ (Thm.~\ref{thm:cliff}) & $\chi = F(\nu)$, $\chif = (n-\nu^*)/b$ on low interior; Gaussian CLT for $\theta \to 0$; packing law $\nu/k \to t_\beta$, $\chif = k$ ($\beta > 0$), width $n^{1/2-o(1)}$ & Simultaneous thinning (eq.~\eqref{eq:tv-bound}), fragment reduction, Neumann-series fractional saturation, prefix permutation coupling \\
\addlinespace[4pt]
$r \ge 3$, cliff $c = 0$ and $-c = e^{-(\lambda+o(1))a}$ (Thm.~\ref{thm:cliff}) & Collapse at $c \ge C L e^{-a}$; fails for $c \le 0$ and $cd \le 1/2 - \varepsilon$; refutes global $\chi = F(\nu)$ at $r = 3, p = 1/2$; second threshold $C_b$ ($\lambda = h/3$ for $r = 3$) & Separate first-round overlap test (eq.~\eqref{eq:overlap-test}), conditional count mean, all-profile bound, winner-event local comparison \\
\addlinespace[4pt]
$r \ge 3$, $\mu_a \ge 2n a^{500a}$ vs.\ $\ln(\mu_a/n) \le a - 1 - \ln a - \varepsilon$ (Thm.~\ref{thm:choice}) & Exact $\ch = \chi = \lceil n/a\rceil$ for \emph{all} $r \ge 3$ and arbitrary lists; $\chi > K$ below $e^{(1-o(1))a}$ & Sparse product family ($T = n Z^5$), near-perfect matchings + $R = Z^4$ uniform partitions, 3-regime list colouring \\
\addlinespace[4pt]
$r \ge 3$, all $n$ and $x \ge 1$ (Thm.~\ref{thm:dp}) & $\chiDP \ge n/(a - 1 + o(1))$; gap $\ge (1 - o(1)) n/a^2$ where $\chi = K$ and $\ge (1 - o(1)) n\ln a / a^3$ for all $x \ge 1$ & Light $(r-1)$-sets up to reset, adaptive shifted deletions with uniform absence bound, exact restoration invariance \\
\addlinespace[4pt]
$r = 2$, fixed $p \in (0, 1)$ (Prop.~\ref{prop:graphs}) & $\ch - \chi \le (\phi(\{\gamma+\lambda\}) + o(1)) n/(\lambda L)^2 \le (1/(1 - e^{-1/\lambda}) - \lambda + o(1)) n/(\lambda L)^2$ ($< 0.06352\, n/L^2$ at $p = 1/2$) & Janson/Boppana--Spencer uniform variable-size independent sets, integral spending schedule, random partial colouring \\
\bottomrule
\end{tabular}
\end{table}

\begin{remark}[Scope, asymptotic onset, and verification disclosure]
\label{rem:scope}
Theorems~\ref{thm:choice} and~\ref{thm:dp} are purely asymptotic (explicit onset thresholds are recorded in Sections~\ref{sec:choice} and~\ref{sec:dp}). This work was developed with AI assistance for proof discovery, verification scripts, Lean~4 formalization, and drafting; it has not yet undergone external human peer review. The deterministic Python suites in \texttt{verify/} check finite identities, exact enumerations, and outward rational enclosures, and the Lean~4.37.0 library in \texttt{lean/} machine-checks finite algebraic, convexity, entropy, and finite DP-cover/restoration theorems using strictly standard axioms; the asymptotic random-hypergraph and random-graph probability statements in Theorems~\ref{thm:cliff}--\ref{thm:dp} and Proposition~\ref{prop:graphs} rest on the proofs below.
\end{remark}

\section{Cutoff Arithmetic, Simultaneous Thinning, and Fixed-Edge Transfer}
\label{sec:setup}

\subsection{Scales, ceiling arithmetic, and logarithmic densities}

For $r \ge 3$ and $s$ on the crossing scale, Stirling's formula gives
\begin{equation}\label{eq:mu-asymp}
\ln \mu_s = s L - \ln(s!) - h\binom{s}{r} + O(s^2/n),
\qquad
\frac{\mu_{s-1}}{\mu_s} = \frac{s}{n - s + 1} e^{h\binom{s-1}{r-1}}.
\end{equation}
Comparing at constant multiples $(1 \pm \varepsilon)(r! L / h)^{1/(r-1)}$ and using decreasing forward ratios yields $a \sim (r! L / h)^{1/(r-1)}$. Hence $h\binom{a + O(1)}{r-1} = (r + o(1))L$ and $\mu_{a-i} = n^{x + i(r-1) + o(1)}$ for each fixed integer~$i$. In particular, $-o(1) \le x \le r - 1 + o(1)$, $a \ln a = o(L)$, and $\ln L = o(a)$. By definition of the cutoff, $\mu_{a+1} < 1/\ln L = o(1)$ even immediately before a reset, so Markov's inequality yields $\alpha(H_p) \le a$ whp (and likewise in $H_m$ by Section~\ref{sec:fixed-m}).

For fixed~$a$, continuous interpolation of the falling factorial gives $dx/dL = (a - x + O(a^2/n))/L$, and consecutive integer steps change $\ln\mu_a$ by $O(a/n)$. Each large integer~$a$ therefore sweeps a full cycle from $x = o(1)$ to $x = r - 1 + o(1)$, with relative change $O(1/a)$ in~$L$. Thus the low phase $0 < x < 1$ and upper phase $1 < x < r - 1$ have logarithmic densities $1/(r - 1)$ and $(r - 2)/(r - 1)$, respectively, with the incomplete final cycle contributing $o(L)$; integral comparison gives the same limits under the discrete measure $\sum 1/n$.

On the event $\alpha \le a$, counting vertices across colour classes gives $\chi \ge \max(K, F(\nu))$. Writing $n = Q a + s$ with $0 \le s < a$ and $b = a - 1$, exact integer arithmetic gives
\begin{equation}\label{eq:ceiling-id}
F(Q) = Q + \lceil s/b\rceil = Q + \bfone_{s > 0} = K,
\qquad
F(j) = j + \left\lceil\frac{n - a j}{b}\right\rceil \quad (0 \le j \le Q),
\end{equation}
so $F(\nu) \ge K$ always, with $F(j) = K$ if and only if $j \ge n - b K$.

\subsection{Simultaneous thinning and product comparison}

Work first in $H_p$. Add up to $a$ dummy vertices in advance, with every new $r$-edge sampled independently with probability~$p$. For each candidate set in layer~$u$ (drawn from either the original pool or the enlarged pool, whose mean differs by a factor $1 + O(a^2/n)$), mark it independently with probability $\rho_u$, and let $X_i$ be the indicator that candidate~$i$ is both marked and independent. Let $T_u$ be the expected marked count in layer~$u$. Call distinct candidates $i, j$ \emph{neighbours} ($i \sim j$) if $|i \cap j| \ge r$.

Let $Y_i$ be mutually independent Bernoulli variables with $\Exp Y_i = p_i := \Exp X_i$.

\begin{lemma}[Simultaneous comparison]
\label{lem:tv}
For every Hamming $1$-Lipschitz function $G$ of the indicator vector (in particular, every event indicator),
\begin{equation}\label{eq:tv-bound}
|\Exp G(X) - \Exp G(Y)| \le 2\sum_i \sum_{j < i:\, j \sim i} (\Exp X_i X_j + p_i p_j).
\end{equation}
\end{lemma}

\begin{proof}
Replace coordinates one by one from the end. At step~$i$, the change is $\Exp[(X_i - p_i)\Delta_i G(X_{<i}, Y_{>i})]$, where $\Delta_i G$ subtracts the value at $0$ from that at~$1$. Setting all earlier neighbours $X_j$ ($j < i$, $j \sim i$) to~$0$ yields a random variable depending only on $r$-edges outside candidate~$i$, hence jointly independent of~$X_i$, so its expectation against $X_i - p_i$ vanishes. Since $|\Delta_i G| \le 1$, zeroing earlier neighbours changes $\Delta_i G$ by at most~$2$ and only on $\bigcup_{j < i,\, j \sim i} \{X_j = 1\}$. Applying the union bound and $|X_i - p_i| \le X_i + p_i$ proves~\eqref{eq:tv-bound}.
\end{proof}

Note that~\eqref{eq:tv-bound} bounds the total-variation distance between the entire random family $X$ and the product family~$Y$ simultaneously: any adaptive choice, residual set, or adversarial list system defined as a function of the family forms a single event, requiring no union bound over list systems or residual sets.

For layers $u, v \le a$, the fraction of pairs with intersection $\ell$ is uniformly at most $n^{-\ell + o(1)}$ (since $\exp(O(a\ln a)) = n^{o(1)}$), and the joint independence gain over $p_u p_v$ is $q^{-\binom{\ell}{r}}$. Because the second finite difference of $-\ell L + h\binom{\ell}{r}$ is $h\binom{\ell}{r-2} \ge 0$, this exponent is convex on the integers, so its maximum over $r \le \ell \le z$ is attained at the endpoints. Thus the pair contribution from layers $u, v$ is at most
\begin{equation}\label{eq:layer-error}
T_u T_v\, n^{o(1)} \left(n^{-r} + \frac{1}{\mu_z}\right),
\qquad
z := \begin{cases} u - 1 & (u = v), \\ \min(u, v) & (u \ne v), \end{cases}
\end{equation}
using $n^{-z}/p_z \le 1/\mu_z$ (the mixed endpoint includes containment of a $b$-set in an $a$-set).

For the low and transition regimes $x \le 1 + o(1)$, keep \emph{all} real $a$-sets and mark the enlarged $b$-layer to mean $n^{1+\gamma}$ with $\gamma = 1/8$. For the upper regime $x \ge 1 + \varepsilon$, mark the enlarged $a$-layer to mean $n^{1+\gamma}$ with $0 < \gamma < \min(1/2, \varepsilon)$. The leading exponents in~\eqref{eq:layer-error} (before $+o(1)$) are:
\begin{center}
\small
\begin{tabular}{@{}lrr@{}}
\toprule
Layer pair & Endpoint $\ell = r$ & Endpoint $\ell = z$ \\
\midrule
Full $(a, a)$ & $2x - r$ & $x - (r - 1)$ \\
Marked $(a, b)$ & $x + 1 + \gamma - r$ & $1 + \gamma - (r - 1)$ \\
Marked $(b, b)$ & $2 + 2\gamma - r$ & $2 + 2\gamma - x - 2(r - 1)$ \\
Upper marked $(a, a)$ & $2 + 2\gamma - r$ & $2 + 2\gamma - x - (r - 1)$ \\
\bottomrule
\end{tabular}
\end{center}
Every entry is strictly negative even at $r = 3$, and every marking probability is at most~$1$.

\subsection{Transfer to fixed edge count \texorpdfstring{$H_m$}{Hm}}
\label{sec:fixed-m}

Assign independent uniform $[0, 1]$ labels to all $M := \binom{n}{r}$ underlying $r$-sets. By binomial tails, the first $\lfloor p M\rfloor$ edges are sandwiched between $H_r(n, p_-)$ and $H_r(n, p_+)$ with $p_\pm := p \pm L/\sqrt{M}$, except with probability $\exp(-\Omega(L^2))$. Keep the deterministic integer $a$ (defined at density~$p$) fixed throughout. Two checks complete the transfer across Theorems~\ref{thm:cliff}--\ref{thm:dp} and Proposition~\ref{prop:graphs}:
\begin{enumerate}[label=\textup{(\roman*)},nosep]
\item For all relevant set sizes $s \le a + 1$, the means change relatively by $1 + O(a^r L/\sqrt{M}) = 1 + o(1)$, negligible even against $e^{-O(a)}$ and $y_*/a^B$. When $x \le 1 + o(1)$, $\Exp[N_a(p_-) - N_a(p_+)] = O(\mu_a a^r L/\sqrt{M}) = o(1)$, so the entire real $a$-family agrees whp across the sandwich, and expectations of $\nu$ and $\nu^*$ differ by $o(1)$ (charging changed sets plus $n$ times the sandwich failure probability). In the lower transition bound of Theorem~\ref{thm:choice}(b), the density shift multiplies the $j$-matching expectation by $(1 + O(a^r L/\sqrt{M}))^j = \exp(o(n/a))$, negligible against $\exp(-\varepsilon j)$; in the graph lower bound of Proposition~\ref{prop:graphs}, it shifts the partition log-expectation by $O(L^2) = o(n L^{-1/2})$.
\item At the shifted densities $p_\pm$, the deterministic integer~$a$ need not equal the cutoff of $H_r(n, p_\pm)$ itself; however, every proof below uses only $\mu_{a+1}(p_\pm) = o(1)$, $x(p_\pm) \le r - 1 + o(1)$, and feasibility of the marking parameters (which all retain a factor-$2$ or additive margin at $p_\pm$). For monotone parameters ($\alpha, \chi, \chif, \ch, \chiDP$), separate upper and lower bounds transfer across the sandwich directly (for DP colouring, an obstructing cover extends over added edges, since extra forbidden tuples cannot create a valid colouring), without assuming that any random equality is itself monotone.
\end{enumerate}

\section{A Matching Lemma with a Separate First Round}
\label{sec:matching}

We prove a self-contained matching lemma inspired by the spread and fragment method of Frankston, Kahn, Narayanan, and Park~\cite{FrankstonKahnNarayananPark2021}, adapted with an explicit large-overlap first-round test that eliminates the logarithmic $\ln\ln n$ cliff loss.

\subsection{Fragment reduction}

\begin{lemma}[Planted fragment bound]
\label{lem:fragment}
Let $\pi$ be a probability distribution on subsets $S$ of size at most~$m$ from a finite ground set, and let $W$ be an independent Bernoulli($u$) subset of the ground set ($u > 0$). Given $(S, W)$, if there exists a support member $T \subseteq W \cup S$ with $|T \setminus W| \le f$, retain one such fragment $T \setminus W \subseteq S$ (breaking ties deterministically); otherwise declare failure. The expected $\pi$-mass lost through failure is at most
\begin{equation}\label{eq:fragment}
\left(\Exp_{S, T \stackrel{\text{\tiny i.i.d.}}{\sim} \pi}\left[\bfone_{\{|S \cap T| > f\}}\, u^{-|S \cap T|}\right]\right)^{1/2}.
\end{equation}
\end{lemma}

\begin{proof}
Write $P$ for the unplanted Bernoulli($u$) law on the ground set. The law of $Z := W \cup S$ has Radon--Nikodym density $B(Z) := \sum_{S \subseteq Z} \pi(S) u^{-|S|}$ relative to~$P$, and conditional on~$Z$, $S$ has posterior weights proportional to $\pi(S) u^{-|S|}$. Draw an independent second sample $T$ from this posterior given~$Z$. Since $Z \setminus W \subseteq S$, failure forces $|S \cap T| > f$. Letting $g(Z)$ be the conditional probability of $\{|S \cap T| > f\}$ given~$Z$ (zero when $B(Z) = 0$), Cauchy--Schwarz gives $\Exp_P[B g] \le (\Exp_P[B^2 g])^{1/2}$. Expanding $B(Z)^2 g(Z)$ and using $P(S \cup T \subseteq Z) = u^{|S \cup T|} = u^{|S| + |T| - |S \cap T|}$ yields~\eqref{eq:fragment}.
\end{proof}

A distribution $\pi$ is \emph{$\tau$-spread} if $\Prob_\pi(J \subseteq S) \le \tau^{|J|}$ for every~$J$.

\begin{corollary}[Spread threshold]
\label{cor:spread}
There is an absolute constant $C_0 > 0$ such that for any $\tau$-spread law $\pi$ on sets of size at most $m \le 2n$, a Bernoulli sample of probability $\min(1, C_0 \tau \ln n)$ contains a support member of $\pi$ whp.
\end{corollary}

\begin{proof}
Iterate Lemma~\ref{lem:fragment} with $f = \lfloor m/2\rfloor$, normalizing surviving mass at each round and stopping if cumulative loss reaches~$1/2$. Before stopping, fragments remain inside their original support members, so the current law stays $2\tau$-spread. Taking $u = B_0 \tau$, \eqref{eq:fragment} bounds the expected fractional loss by
\[
\left(\sum_{m/2 < i \le m} \binom{m}{i} (2/B_0)^i\right)^{1/2}
\le \bigl[\sqrt{2}\,(2/B_0)^{1/4}\bigr]^m.
\]
Choose $B_0 = 512$ while $m \ge \ln\ln n$ (ratio $\sqrt{2}/4 < 1$) and $B_0 = \sqrt{\ln n}$ thereafter. Summing over distinct positive ranks gives total expected loss $o(1)$, so by Markov positive mass survives to rank~$0$ whp; tracing fragments backwards yields a support member in the union of the rounds, which is dominated by a single Bernoulli sample of probability $O(\tau\ln n)$.
\end{proof}

\subsection{Uniform partial matchings and the large-overlap test}

Define $I(t) := t + (1 - t)\ln(1 - t)$ on $[0, 1)$ with $I(1) := 1$, and $J(t) := I(t)/t$ for $t \in (0, 1]$ with $J(0) := 0$. Since $I'(t) = -\ln(1 - t)$ is strictly increasing, $J$ increases strictly from $0$ to~$1$.

For $j$ disjoint $s$-sets on $N$ vertices, set $U := \binom{N}{s}$ and $t := sj/N$. A uniform $j$-matching contains $i \le j$ prescribed pairwise disjoint blocks with probability
\begin{equation}\label{eq:spread-matching}
\frac{(j)_i (s!)^i}{(N)_{si}}
\le \left[\frac{j}{U} \exp\bigl(s J(si/N)\bigr)\right]^i,
\end{equation}
using $\Lambda_N(v) := \ln(N^v / (N)_v) \le N I(v/N)$ via left Riemann sums (and incompatible prescriptions have probability~$0$). By Corollary~\ref{cor:spread}, independent candidates of mean count at least $C_0 j e^{s J(t)} \ln n$ contain a $j$-matching whp for $N \le 2n$.

For candidate probability $u$, let
\[
M_i(u) := \frac{(N)_{si}\, u^i}{(s!)^i i!} = \frac{(U u)^i}{i!} \frac{(N)_{si}}{(N)_s^i}
\]
be the expected number of unordered $i$-matchings (valid also for actual independent sets at $u = p_s$ in $H_p$, since disjoint blocks test disjoint edges). By double counting, the probability that a random second $j$-matching contains a prescribed compatible $i$-subset of a fixed $j$-matching is $\binom{j}{i} u^i / M_i(u)$. Hence the square of the loss bound~\eqref{eq:fragment} is at most
\begin{equation}\label{eq:overlap-test}
\sum_{i = f + 1}^j \frac{\binom{j}{i}^2}{M_i(u)}.
\end{equation}
Whenever~\eqref{eq:overlap-test} is $o(1)$, whp at least half the mass survives the first round; the surviving fragments have spread at most $2(j/U) e^{s J(sf/N)}$ by~\eqref{eq:spread-matching} (using only $i \le f$), so an independent second round of mean $2 C_0 j e^{s J(sf/N)} L$ finishes whp.

\subsection{Uniform first-moment estimate}

For $s = a$, $K_N := N/a$ with $N = n^{1 + o(1)}$, $d_N := U u / K_N$, $c_N := \ln d_N - a + 1$, and $t := i/K_N \in (0, 1]$, Stirling's formula (with $0\ln 0 := 0$) gives uniformly for $1 \le i \le K_N$:
\begin{equation}\label{eq:Mi-stirling}
\ln M_i(u) = K_N\bigl[t c_N - t\ln t - a(1 - t)\ln(1 - t)\bigr] + O(L + a),
\end{equation}
using $\Lambda_N(ai) = N I(t) + O(L)$ and $i \Lambda_N(a) = O(a)$. Equivalently, the per-block log-mean is $\ln(d_N/t) + 1 - a J(t) + O((L + a)/i)$.

\section{Completion, Phase Interiors, and Anti-Concentration}
\label{sec:interiors}

In the joint product experiment of Section~\ref{sec:setup}, choose a maximum $a$-matching by a fixed deterministic tie-breaking rule using the $a$-layer only, and set $R := n - a\nu$. For any fixed $0 < \xi < \gamma = 1/8$, whenever
\begin{equation}\label{eq:completion-threshold}
R \ge n \exp(-\xi L / a),
\end{equation}
pad the residual with fewer than~$b$ dummy vertices so that its size is divisible by~$b$. Conditional on the $a$-layer, the marked $b$-layer coins are independent and have conditional mean on the padded residual at least $n^{1 + \gamma - \xi - o(1)}$ by the ratio of binomial coefficients, beating~\eqref{eq:spread-matching} even at $t = 1$. Deleting dummies leaves no empty block. Thus by Lemma~\ref{lem:tv} and the lower bound $\chi \ge F(\nu)$, the event that~\eqref{eq:completion-threshold} holds and $\chi \ne F(\nu)$ has probability $o(1)$. This remains valid if $R$ is reduced by $O(a)$, and in particular covers $R \ge n/a^B$ for every fixed~$B$.

For $x \le 1 - \varepsilon$, Markov gives $a N_a \le n^{1 - \varepsilon/2}$ whp, so~\eqref{eq:completion-threshold} holds. For $x \ge 1 + \varepsilon$, the marked upper $a$-layer has a perfect matching whp on both a fixed real subset of size $a\lfloor k\rfloor$ and the padded pool of size $a K$ by~\eqref{eq:spread-matching}, establishing $\nu = \lfloor k\rfloor$, $\chi = K$, and $\alpha = a$. For $x \le 1 + o(1)$ with $\mu_a \to \infty$, Lemma~\ref{lem:tv} gives $\alpha = a$ whp.

\subsection{Centring, Gaussian fluctuations, and collision-scale refutation}

In the product experiment, let $P$ denote either $\nu$ or $\nu^*$, and put $D := N_a - P$. Flipping one candidate coin changes $D$ by at most~$1$ and leaves $D$ unchanged unless another present candidate intersects it. By Efron--Stein / variance tensorization,
\[
\Var D \le \mu_a \cdot \frac{\mu_a a^2}{n} = \mu_a \theta.
\]
Hence when $\theta \to 0$ and $\mu_a \to \infty$, $(P - \Exp P)/\sqrt{\mu_a}$ converges to $\calN(0, 1)$ by the binomial CLT. Transferring distributions and means via Lemma~\ref{lem:tv} and Section~\ref{sec:fixed-m} yields the two CLTs of Theorem~\ref{thm:cliff}(a) (requiring $\sqrt{\mu_a}/a \to \infty$ for $\chi$ so rounding is $o(1)$).

Directly in $H_p$, toggling one $r$-edge~$e$ changes $D$ by at most $Z_e + Y_e(Y_e - 1)$ in square, where $Y_e$ counts independent $a$-sets through~$e$ in the absent state and $Z_e$ those meeting another independent $a$-set; summing charges each ordered intersecting pair at most $2\binom{a}{r}$ times, giving
\[
\Var_p D \le O_q\bigl(\tbinom{a}{r}\bigr)\bigl[\mu_a^2 a^2 / n + n^{2x - r + o(1)} + n^{x - (r-1) + o(1)}\bigr] = o(\mu_a)
\]
on compact low interiors. Since $D$ decreases upon adding edges, conditioning $e(H_p)$ on either side of $\lfloor p M\rfloor$ gives $\Var_m D \le 3\Var_p D$. At $x = o(1)$, $N_a$ is within $o(1)$ total variation of $\mathrm{Poisson}(\mu_a)$ and both optima equal $N_a$ whp.

\begin{proposition}[Failure of the $\sqrt{\mu_a}$ normal law past the collision scale]
\label{prop:collision-refute}
If $x = 1 + o(1)$ and $\theta \ge c_0 > 0$, then in the product experiment $\Exp\nu \le (1 - \eta)\mu_a$ for some fixed $\eta > 0$ (and $\Exp\nu = o(\mu_a)$ if $\theta \to \infty$). Since $\Var\nu \le \Exp\nu$, the centred variable $(\nu - \Exp\nu)/\sqrt{\mu_a}$ cannot converge to $\calN(0, 1)$ (and converges to~$0$ in probability when $\theta \to \infty$).
\end{proposition}

\begin{proof}
In the product model, deleting a present candidate decreases an optimal packing by at most its weight in $[0, 1]$, so Efron--Stein gives $\Var P \le \Exp P$. Conditioning on $N_a = m' \sim \mu_a$ (no repeats whp in sampling with replacement since $(m')^2/\binom{n}{a} = o(1)$), the expected number of disjoint $j$-subfamilies is at most $(1 + o(1))\binom{m'}{j} e^{-a^2 j(j-1)/(2n)}$. Taking $j = \lceil (1 - 2\eta) m'\rceil$ with binary entropy $H(2\eta) < c_0 (1 - 2\eta)^2/4$ sends this expectation to~$0$, proving $\Exp\nu \le (1 - \eta)\mu_a$ (and any fixed fraction vanishes if $\theta \to \infty$). Truncating the square rules out $\calN(0, 1)$ convergence. In particular, the first integer crossing of $\mu_a/n = 1$ (where $\theta \sim a^2$) separates the collision scale $x = 1 - 2(\ln a)/L + O(1/L)$ from the packing cliff.
\end{proof}

\subsection{Hidden packing window and anti-concentration at every \texorpdfstring{$n$}{n}}

Assume $x = 1 + o(1)$ and $(\ln d)/a \to \beta \in [-\infty, \infty]$. For any fixed $t > t_\beta$, \eqref{eq:Mi-stirling} rules out a $\lfloor tk\rfloor$-matching by Markov; for any fixed $0 < t < t_\beta$, \eqref{eq:spread-matching} produces one whp since $\ln L = o(a)$. Thus $\nu/k \to t_\beta$ in probability. For any fixed $c \le -\varepsilon$, \eqref{eq:Mi-stirling} at $j = \lfloor k(1 - a^{-2})\rfloor$ has per-block log-mean at most $-\varepsilon + O((\ln a)/a) + o(1)$, so $R \ge n/a^2$ whp; hence~\eqref{eq:completion-threshold} gives $\chi = F(\nu)$ whp and excludes $\chi = K$ (which forces $R \le ab$). For all~$\beta$, completing via~\eqref{eq:completion-threshold} when $R \ge n/a^3$ and singletons otherwise gives $\chi = k + (1 - t_\beta + o_{\Prob}(1)) k/b$.

\begin{proof}[Proof of fixed-confidence width $n^{1/2 - o(1)}$ in Theorem~\ref{thm:cliff}(b)]
Fix $0 < \beta < 1$ (or $x = 1 + o(1)$ with $c \le -\varepsilon$). The upper bound $O_\lambda(1 + \sqrt{k}/b)$ on the $\lambda$-width follows from $\Var\nu \le \Exp\nu \le k$ in the product model, rounding, and Lemma~\ref{lem:tv}.

For the lower bound, order all $U = \binom{n}{a}$ candidates by a uniform permutation independent of $B \sim \mathrm{Bin}(U, p_a)$, so the first~$B$ form the product model. Fix $A > 1$ and consider the count window $B \in [\mu_a - A\sqrt{\mu_a},\, \mu_a + A\sqrt{\mu_a}]$. Comparing the upper end to a Bernoulli model of mean $\mu_a + (A + L)\sqrt{\mu_a}$ (which shares the same $\beta$, or satisfies $c \le -\varepsilon/2$), whp at least $\delta n$ vertices remain uncovered throughout the window, with $\delta \in (0, 1 - t_\beta)$ fixed (or $\delta = 1/(2a^2)$ when $c \le -\varepsilon$).

At each step of the permutation, recompute an optimal matching deterministically from the prefix. By maximality, \emph{no previously exposed candidate lies wholly inside the current residual}. Until the residual drops below $\delta n$, the next unexposed set therefore increases $\nu$ with conditional probability at least
\[
\frac{\binom{\lfloor \delta n\rfloor}{a}}{U} \ge z := (\delta/2)^a = n^{-o(1)}.
\]
After stopping, count every step as a success so the increments dominate i.i.d.\ $\mathrm{Bernoulli}(z)$ trials. For $w := \lfloor \sqrt{\mu_a}/L\rfloor$, a Chernoff bound and union over $O_A(\sqrt{\mu_a})$ contiguous runs of length~$w$ show that whp every such run increases $\nu$ by at least $wz/2$. On this good permutation event, by monotonicity and~\eqref{eq:ceiling-id}, any real interval of $F(\nu)$ of length $wz/(4b)$ covers at most $wz/4 + b < wz/2$ values of $\nu$, hence at most $w + 1$ counts~$B$. Since $\max_m \Prob(B = m) = O(1/\sqrt{\mu_a})$ by Stirling, the maximum mass on any interval of length $wz/(4b) = n^{1/2 - o(1)}$ is at most $O(1/L) + A^{-2} + o(1)$. Letting $A \to \infty$ and transferring via Lemma~\ref{lem:tv}, Section~\ref{sec:fixed-m}, and~\eqref{eq:completion-threshold} completes the proof.
\end{proof}

\section{Sharp Packing Cliff, Global-Formula Refutation, and Second Threshold}
\label{sec:cliff}

\subsection{Removing the \texorpdfstring{$\ln\ln n$}{ln ln n} loss at collapse}

\begin{proof}[Proof of Theorem~\ref{thm:cliff}(c), upper side]
We may assume $x = 1 + o(1)$. Work in the product model on $N = a\lfloor k\rfloor$ real vertices or $N = a K$ padded vertices, so $K_N := N/a$ is integral and the available degree is $d(1 + O(a^2/n))$. Target $j = K_N$ and choose $f = \lfloor K_N / a\rfloor$. By~\eqref{eq:spread-matching}, since $a J(1/a) = O(1)$, the second round costs at most $C_1 L$ in degree units. When $c \ge C L e^{-a}$ with $C$ sufficiently large, thinning down to the minimal density leaves the first round with $c_N \ge L e^{-a}$.

With $t = i/K_N$, $y = 1 - t$, and binary entropy $H(t) := -t\ln t - y\ln y$, we have $\ln\binom{j}{i} \le K_N H(t)$ for all $j \le \lfloor K_N\rfloor$. By~\eqref{eq:Mi-stirling},
\begin{equation}\label{eq:overlap-bracket}
\ln M_i - 2\ln\binom{j}{i}
\ge K_N\bigl[t c_N - t\ln t + a y \ln(1/y) - 2 H(t)\bigr] - O(L + a).
\end{equation}
For $1/a \le t \le 1/2$, we have $y\ln(1/y) \ge t/2$ and $H(t) \le t\ln(e/t)$, so the bracket is at least $a t / 3$ for large~$a$ whenever $c_N \ge -o(1)$. For $1/2 \le t \le 1$, the elementary inequality $H(t) \le 3 y \ln(1/y)$ (proved formally in Lean) yields bracket at least $t c_N + (a - 6) y \ln(1/y) \ge L e^{-a}/2$. Since $K_N L e^{-a} \gg L$, the sum~\eqref{eq:overlap-test} is $o(1)$. Thus the two-round procedure produces both a floor matching and a padded $K$-colouring whp.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:cliff}(c), lower side]
For $c \le -\varepsilon$, collapse fails by Section~\ref{sec:interiors}. Suppose now $c = o(1)$ with $c d \le 1/2 - \varepsilon$ for fixed $\varepsilon > 0$. Work in the full $a$-coin model on real vertices. Conditional on $B = m'$ present $a$-sets, the family is a uniform $m'$-subset of the $U = \binom{n}{a}$ candidates, so the conditional expected number of $j$-matchings equals
\[
M_j(p_a) \frac{(m')_j}{(U)_j p_a^j}.
\]
Whp $m' = \mu_a + O(L\sqrt{\mu_a})$. Set $j := \lfloor k(1 - 1/(d a^3))\rfloor$. Using $\ln(1 - v) \le -v$ and $d = n^{o(1)}$, the per-block logarithm of the conditioning factor is at most
\[
\ln(m'/\mu_a) - \frac{j - 1}{2 m'} + O(j/U) = -\frac{1}{2d} + o(1/d).
\]
Meanwhile, the residual term in~\eqref{eq:Mi-stirling} per block is $(\ln d + 3\ln a + 1)/(d a^2) = O(1/(ad))$, so $d$ times the conditional per-block log-mean equals $cd - 1/2 + O(1/a) \le -\varepsilon/2$ for large~$a$ (we record the explicit $O(1/a)$ rate, as moderate~$a$ shows a visible positive $1/a$ shift). Hence the conditional expectation is at most $\exp(-\varepsilon j / (2d)) = o(1)$, forcing $R \ge n/(d a^3) \gg a^2$ and $\chi > K$ whp. Transfer to $H_p$ and $H_m$ uses the whole $a$-family.
\end{proof}

\subsection{All-profile upper bound and refutation of global \texorpdfstring{$\chi = F(\nu)$}{chi = F(nu)}}

For integer $K' \ge k$, put $D := a K' - n$ and $u_s := n^s p_s / s!$. If a colouring with at most $K' \le n$ classes exists on $\alpha \le a$, splitting classes produces exactly $K'$ nonempty classes of size at most~$a$. Ordering the classes, dividing by $K'!$, noting that $u_{s-1}/u_s = (s/n) e^{h\binom{s-1}{r-1}}$ increases with~$s$ (so each unit of deficit below~$a$ costs at most $u_b/u_a$), and bounding ordered deficit vectors by $\binom{K' + D - 1}{D}$ yields the all-profile log-expectation bound in $H_p$:
\begin{equation}\label{eq:all-profile}
B(K') := \ln(n!) - n L + K'\ln u_a - \ln(K'!) + D\ln(u_b/u_a) + D\ln\!\left(\frac{e(K' + D)}{D}\right)
\end{equation}
(with the final term $0$ when $D = 0$).

\begin{proof}[Proof of global-formula refutation at $r = 3$, $p = 1/2$]
Set $r = 3$, $p = 1/2$, $H := \ln 2$, and $Y := 2^{-a}$. For each large integer~$a$, pick the first integer~$n$ satisfying $\ln\bigl[\binom{n-1}{a-1} 2^{-\binom{a}{3}}\bigr] \ge a - 1 - \frac{1}{2} a^2 Y$. Then $L \sim H a^2 / 6$, the one-step error $O(a/n)$ is $o(a^2 Y)$, $x = 1 + o(1)$, $\mu_{a+1} = n^{-1 + o(1)}$, and $a$ is the exact cutoff. Put $j := \lfloor (1 - Y) k\rfloor$.

\emph{Packing exists.} Applying Section~\ref{sec:matching} with $N = n$, $f = \lfloor k/a\rfloor$, the second round costs $O(L e^{-a}) = o(a^2 Y)$ in~$c$ since $H < 1$, leaving $c_N = -(1/2 + o(1)) a^2 Y$. On $Y \le y \le 1/2$, concavity gives $y\ln(1/y) \ge Y\ln(1/Y) = H a Y$, so the bracket in~\eqref{eq:overlap-bracket} is at least $(H - 1/2 - o(1)) a^2 Y > 0$. Thus~\eqref{eq:overlap-test} vanishes and $\nu \ge j$ whp (moreover $R/(nY) \to 1/(2H)$ in probability).

\emph{Completion at $K'$ fails.} Set $K' := \lceil k + 2 k Y / b\rceil$. Whp $F(\nu) \le F(j) \le k + k Y / b + O(1)$. In~\eqref{eq:all-profile}, $D = (2 + o(1)) k Y$, $\ln(u_b/u_a) = (2 + o(1))L = (H/3 + o(1)) a^2$, the deficit entropy is $O(a k Y)$, and the first four terms evaluate to $-(1/2 + o(1)) k a^2 Y$. Hence
\[
B(K') \le \left(-\frac{1}{2} + \frac{2\ln 2}{3} + o(1)\right) k a^2 Y \longrightarrow -\infty,
\]
because $2\ln 2 / 3 = 0.462098\dots < 1/2$. Markov gives $\chi > K'$ whp, establishing $\chi - F(\nu) \ge (1 - o(1)) k Y / b \to \infty$ in both $H_p$ and $H_m$.
\end{proof}

\subsection{The second completion threshold and higher uniformity}
\label{sec:second-threshold}

Fix $x = 1 + o(1)$ with $-c = \exp[-(\lambda + o(1))a]$, $0 < \lambda < 1$, and let $y_* \in (0, 1/4)$ be the unique small root of $G(y) = (1 - y)c - (1 - y)\ln(1 - y) - a y\ln y = 0$. Since $G(0) = c < 0$, $G(1/4) > 0$, and $G'(y) = (\lambda + o(1))a^2 > 0$ near~$y_*$, we have $y_* = e^{-(\lambda + o(1))a}$. Put $D_b(v) := \binom{v - 1}{b - 1} p_b$ and $C_b := \ln D_b(\lfloor n y_*\rfloor) - b + 1$.

\emph{Location of $R$.} Set $j_\pm := \lfloor k(1 - y_* \pm y_*/a^4)\rfloor$ (rounding up for $j_+$). By~\eqref{eq:Mi-stirling} and $G' \sim \lambda a^2$, $j_+$ is excluded with log-mean $-\Omega(k y_*/a^2)$. At $j_-$, the second round costs $O(L e^{-a}) = o(y_*/a^2)$ in~$c$; for $t = i/k \le 1 - 2y_*$, \eqref{eq:overlap-bracket} suffices directly, while for $t > 1 - 2y_*$ with $v := (j_- - i)/k$, the log-mean is $\Omega(k y_*/a^2) + \Omega(k a^2 v)$ against $2\ln\binom{j_-}{i} \le 2 k v \ln(e/v) = O(k a v + k y_*/a^5)$. Thus~\eqref{eq:overlap-test} vanishes and $R = n y_*(1 + O(a^{-4}))$ whp. (The identical proof at fixed $c < 0$ yields $R/n \sim |c|/(a\ln a)$ and $\chi - k \sim |c|k/(ab\ln a)$.)

\emph{Positive side ($C_b \ge \varepsilon$): winner-event local comparison.} In $H_p$, fix a candidate maximum matching $M_0$ under a predetermined total order (maximizing size first), force its internal edges absent, and let $E$ be the event that $M_0$ wins. Because $E$ forbids all larger or preferred independent $a$-matchings, $E$ is an \emph{increasing} event in the remaining underlying edge bits (which are product Bernoulli before conditioning on~$E$). Pad the residual of $M_0$ by fewer than~$b$ dummies, and for a candidate $b$-set~$B$ on the padded residual let $A_B$ be the event that $B$ is independent. Define the relaxed event $E_0 \supseteq E$ by declaring unavailable every real $a$-set meeting $B$ in at least~$r$ vertices. Then $E_0$ is increasing and \emph{exactly independent} of $A_B$ (it uses no $r$-edge inside~$B$). By Harris's inequality (conditioning on $E_0$ lowers the chance of each independent set),
\[
\Prob(E \mid A_B) \ge \Prob(E_0)\left[1 - \sum_{A:\, |A| = a,\, |A \cap B| \ge r} \Prob(A\text{ independent} \mid A_B)\right].
\]
Recording the intersection sizes $\ell_0 \ge r$ with $B$ and $\ell_1, \dots, \ell_s \ge r$ with matching blocks of $M_0$ (all $\le a - 1$), the sum is bounded by
\[
\sum_{s \ge 0} \mu_a n^{o(1)} n^s \prod_{i=0}^s \bigl(n^{-\ell_i} q^{-\binom{\ell_i}{r}}\bigr)
\le n^{1 - r + o(1)},
\]
since each factor in parentheses is at most $n^{-r + o(1)}$ by convexity and $\mu_{a-1} = n^{r + o(1)}$. Because $\Prob(E_0) \ge \Prob(E)$, we obtain $\Prob(A_B \mid E) \ge p_b(1 - n^{1 - r + o(1)})$ uniformly in $M_0, B$. Coupling the edge bits conditioned on $E$ above the unconditioned product edges with shared marks, a marked $b$-layer on the padded residual of mean $n^{1 + o(1)}$ loses at most $n^{2 - r + o(1)} = o(1)$ expected sets under~$E$. Thinning on the padded residual to degree $e^{b - 1 + \varepsilon/2}$ and applying Lemma~\ref{lem:tv} and Section~\ref{sec:cliff} (with $b$ replacing~$a$) produces a perfect $b$-matching whp, proving $\chi = F(\nu)$ whp.

\emph{Negative side ($C_b \le -\varepsilon$).} Set $K' := F(j_-)$, $D := a K' - n$, and $j' := K' - D = n - b K'$. Then $R' := n - a j' = b D = n y_*(1 + O(a^{-4}))$ and $\ln M_{j'} = O(k y_*/a^2 + a L) = o(D)$. The mean for profile $(j', D)$ of sizes $a, b$ has logarithm $\ln M_{j'} + D(C_b + o(1)) = D(C_b + o(1))$ by~\eqref{eq:Mi-stirling}. All profiles with $K'$ nonempty classes of size at most~$a$ together have mean at most this joint mean times $\binom{K' + D - 1}{D}/\binom{K'}{D} = \exp(O(D^2/K')) = \exp(o(D))$ by~\eqref{eq:all-profile}. For $C_b \le -\varepsilon$, Markov excludes $K'$-colourings, hence $\chi > F(\nu)$ whp.

\emph{Location of the threshold and cosmetic-gap closure.} Exact degree ratios yield
\[
C_b = 1 + c + \ln(b/a) + \ln(u_b/u_a) + (a - 2)\ln y_* + o(1).
\]
For $r \ge 4$, $\ln(u_b/u_a) = (r - 1 + o(1))L \gg a^2$, so $C_b \to +\infty$ on the entire exponential scale. For $r = 3$, $C_b/a^2 \to h/3 - \lambda$, establishing $\lambda = h/3$ as the separating exponent. Moreover, with $\gamma = 1/8$, condition~\eqref{eq:completion-threshold} reads $y \ge \exp(-\xi h a / 6)$, so Section~\ref{sec:interiors} already gives $\chi = F(\nu)$ whp for $r = 3$ whenever $-c \ge e^{-\lambda a}$ with fixed $\lambda < h/48$, closing the gap between $c \le -\varepsilon$ and the exponential scale. On the critical line $\lambda = h/3 < 1$ with $Y = e^{-\lambda a}$ and $-c = A a^2 Y(1 + z/a + o(1/a))$ ($A > 0$, $B := A/\lambda$), Stirling gives $L = (\lambda/2)a(a-2) + \ln a + O((\ln a)/a)$, $\ln(u_b/u_a) = \lambda a^2 - (7\lambda/2)a + 3\lambda + o(1)$, and
\begin{equation}\label{eq:second-cliff-refined}
C_b = a\bigl(\ln B - \tfrac{3}{2}\lambda\bigr) + 1 + 3\lambda - 2\ln B + z + \frac{\ln B}{\lambda} + o(1),
\end{equation}
so completion holds for $A > \lambda e^{3\lambda/2}$ and fails for $A < \lambda e^{3\lambda/2}$, while at $A = \lambda e^{3\lambda/2}$ we have $C_b = z + 5/2 + o(1)$.

\emph{Width up to the cliff for $r \ge 4$.} Suppose $r \ge 4$, $x = 1 + o(1)$, and $c \le 0$ or $cd \le 1/2 - \varepsilon$. Along subsequences with $c \to 0$, Section~\ref{sec:cliff} gives $R \ge n e^{-2a}$ whp. Because $2a^2 = o(L)$ for $r \ge 4$, \eqref{eq:completion-threshold} holds (giving $\chi = F(\nu)$) and the anti-concentration step of Section~\ref{sec:interiors} applies with uncovered fraction $\delta = e^{-2a}$ since $(e^{-2a}/2)^a = n^{-o(1)}$ and the enlarged mean shifts $c$ by $O_A(L/\sqrt{\mu_a}) = o(1/d)$. For $r = 3, h > 3$, $R \ge n/(d a^3)$ still gives $\ln D_b(R) - b + 1 \ge (h/3 - 1 + o(1))a^2$, so the winner-event comparison yields $\chi = F(\nu)$ whp (without extending the $n^{1/2 - o(1)}$ width claim, as $(e^{-2a})^a$ loses a fixed power of~$n$ at $r = 3$).

\section{Fractional Chromatic Number and Exact Saturation}
\label{sec:fractional}

In any optimal fractional colouring, moving excess weight at a vertex to subsets deleting it makes every vertex load equal to~$1$. On $\alpha \le a$, the weight on $a$-sets is at most $\nu^*$, yielding the lower bound $\chif \ge (n - \nu^*)/b \ge k$.

\emph{Fractional completion.} Choose an optimal fractional $a$-matching deterministically from the real $a$-layer in the product experiment, with residual loads $z_v \in [0, 1]$ and $S := \sum_v z_v = n - a\nu^*$. Whenever $S \ge n\exp(-\xi L / a)$ for fixed $\xi < \gamma$, put $m_0 := b\lfloor S/b\rfloor$. The vector $m_0 z / S \in [0, 1]^n$ has integer coordinate sum~$m_0$, so it is a convex combination of $0/1$ indicators of $m_0$-subsets; by Carath\'eodory's theorem, at most $n + 1$ subsets suffice. Splitting the marked $b$-layer into $\lceil 10 L\rceil$ independent subrounds (each still exceeding~\eqref{eq:spread-matching} with failure $< 1/2$) gives failure $o(n^{-2})$ per subset. A union bound over the at most $n + 1$ subsets and scaling by $S/m_0$ covers~$z$ with total weight $S/b$, proving $\chif = (n - \nu^*)/b$ whp (in particular throughout $0 < x < 1$ and whenever $d \le \xi L/(2a)$ by counting isolated vertices).

\emph{Exact fractional saturation ($\chif = k$) for mean degree $D \ge L^{12}$.} This applies to the full product $a$-layer for every $\beta > 0$ and the marked upper $a$-layer (restricted to real vertices). Let $v_e \in \{0, 1\}^n$ be the incidence vector of candidate~$e$, $X_e$ its coin of mean~$u$, and $A := \sum_e X_e v_e v_e^\top$. Then $\Exp A = D[(1 - \rho) I_n + \rho \mathbf{1}\mathbf{1}^\top]$ with $\rho = (a - 1)/(n - 1)$. Put $m := \lceil L\rceil$ and $Z := (A - \Exp A)/D$.
\begin{itemize}[nosep]
\item \emph{Operator norm:} Expanding $\Exp[\operatorname{tr}((A - \Exp A)^{2m})]$, each distinct edge in a surviving cyclic word occurs at least twice (costing $\le u$ in centred absolute moment), consecutive edges intersect (inner product $\le a$), and there are at most $(2m)^{2m}$ equality patterns and $(nD/a)(aD)^{s-1}$ weighted edge choices for $s \le m$ distinct edges. Dividing by $(D/4)^{2m}$ gives $n[64 m^2 a^3 / D]^m = o(1)$, so $\|Z\|_2 \le 1/4$ whp.
\item \emph{Coordinatewise control:} For each vertex~$i$ and $1 \le t \le 4m$, put $\ell := 2 m t \le 8 m^2$. Expanding $\Exp[(Z^t \mathbf{1})_i^{2m}]$ yields $2m$ paths of length~$t$ starting at~$i$, with at most $\ell/2$ distinct edges and $\ell^\ell$ patterns, giving $\Exp[(Z^t \mathbf{1})_i^{2m}] \le (\ell^2 a^3 / D)^{\ell/2}$. Since $a = O(\sqrt{L})$, Markov and a union bound over all $(i, t)$ give $\|Z^t \mathbf{1}\|_\infty \le L^{-t}$ simultaneously whp (since $\ell^2 a^3 L^2 / D = O(L^{15/2}/D) = O(L^{-9/2})$).
\end{itemize}
Therefore $z := [(1 - \rho) I_n + Z]^{-1} \mathbf{1}$ has every coordinate $1 + o(1)$ via its Neumann series (first $4m$ terms contribute $O(1/L)$ in $\ell_\infty$, tail contributes $O(\sqrt{n}\, 3^{-4m}) = o(1)$). Since $A z = D(1 + \rho \sum_i z_i)\mathbf{1}$, assigning each present set weight $v_e^\top z / [D(1 + \rho\sum_i z_i)] > 0$ yields a positive fractional perfect matching, proving $\nu^* = k$ and $\chif = k$ whp without any divisibility assumption.

\begin{proof}[Proof of Corollary~\ref{cor:roundup}]
On compact subsets of the upper phase $1 < x < r - 1$, Theorem~\ref{thm:cliff}(a) gives $\chi = \lceil n/a\rceil$ and $\chif = n/a$ whp, so $\chi = \lceil \chif\rceil$ immediately. In the packing window ($0 < \beta < 1$), Theorem~\ref{thm:cliff}(b) gives $\chif = k = n/a$ whp and $\chi = k + (1 - t_\beta + o_{\Prob}(1)) k/b = n/a + (1 - t_\beta + o_{\Prob}(1)) n/a^2$. On compact subsets of the low phase $0 < x < 1$ (so $x \le 1 - \varepsilon$ for fixed $\varepsilon > 0$), Theorem~\ref{thm:cliff}(a) gives $\chi = \lceil (n - \nu)/b\rceil$ and $\chif = (n - \nu^*)/b$ whp. In the product experiment of Section~\ref{sec:setup}, the expected number of pairs of $a$-sets sharing $\ell \ge 2$ vertices is at most $\mu_a^2 \sum_{\ell = 2}^{a - 1}(a^2/(n - a))^\ell = n^{2x - 2 + o(1)} = o(1)$, and the expected number of linear Berge cycles of length $j \ge 3$ is at most $\sum_{j \ge 3} (a^2 \mu_a/(n - 1))^j = O(n^{3(x - 1) + o(1)}) = o(1)$. By Lemma~\ref{lem:tv} and Section~\ref{sec:fixed-m}(i), the $a$-set hypergraph is whp linear and Berge-acyclic, hence $\nu^* = \nu$ whp and $\chi = \lceil (n - \nu^*)/b\rceil = \lceil \chif\rceil$ whp.
\end{proof}

\section{Exact Choice Number \texorpdfstring{$\ch = \chi = \lceil n/a\rceil$}{ch = chi = ceil(n/a)} for Every \texorpdfstring{$r \ge 3$}{r >= 3}}
\label{sec:choice}

We now prove Theorem~\ref{thm:choice}. Throughout this section $r \ge 3$ and $p \in (0, 1)$ are fixed, and $\alpha \le a$ holds whp, giving the universal lower bound $\ch(H) \ge \chi(H) \ge K = \lceil n/a\rceil$.

\subsection{Sharper lower transition bound (Theorem~\ref{thm:choice}(b))}

Suppose $\ln(\mu_a / n) \le a - 1 - \ln a - \varepsilon$ for a fixed $\varepsilon > 0$. On $\alpha \le a$, any $K$-colouring uses at least $j := K - (a - 1)$ disjoint independent $a$-sets, since $a K - n \le a - 1$. Because disjoint blocks test disjoint edges, the expected number of unordered $j$-matchings of independent $a$-sets is $M_j(p_a) = (\mu_a^j / j!) \cdot (n)_{aj} / (n)_a^j$. Since $n - aj = O(a^2)$, Stirling's formula gives
\[
\frac{1}{j}\ln M_j(p_a)
= \ln\frac{\mu_a}{n} - (a - 1 - \ln a) + o(1)
\le -\varepsilon + o(1).
\]
Markov's inequality therefore gives $\chi(H_p) > K$ whp (and likewise in $H_m$ by Section~\ref{sec:fixed-m}(i)). In particular, crossing $\mu_a \ge 2n$ at fixed~$a$ produces integer sequences with $x > 1$ and $\mu_a \sim 2n$ on which $\chi > K$ whp, while more generally the exact-equality transition for $\ch = \chi = K$ is pinned between $e^{(1 - o(1))a}$ and $2a^{500a}$ in $\mu_a/n$.

\subsection{Sparse random family and simultaneous structural properties}

To extend exact list colouring down to $r = 3$ and $x \ge 1 + \varepsilon$, a dense marked layer of mean $n^2/2$ fails the comparison bound~\eqref{eq:layer-error} (which pays $n^{4 - r}$). On the other hand, thinning to mean $T = n^{1 + \theta}$ ($\theta < 1/2$) encounters a genuine \emph{structural obstruction}: a typical vertex has degree $n^{\theta + o(1)}$, so deleting one vertex from each incident block (plus fewer than~$a$ vertices for divisibility) isolates that vertex using $o(n e^{-Ca})$ deletions, defeating uniform perfect matching on near-full subsets. We bypass this obstruction completely by replacing uniform perfect matching with near-perfect matchings on near-full subsets together with a polynomial-scale sequence of $R$ full padded partitions.

Pad the vertex set to $N := a K$ by adding fewer than~$a$ dummies, and set
\begin{equation}\label{eq:list-params}
Z := a^{100a}, \qquad T := n Z^5, \qquad R := Z^4, \qquad w := \lceil n / a^{60}\rceil.
\end{equation}
Under $\mu_a \ge 2T = 2n a^{500a}$, marking the padded $a$-layer to mean~$T$ is feasible, and the comparison error~\eqref{eq:layer-error} is $T^2 n^{o(1)}(n^{-r} + 1/\mu_{a-1}) = n^{2 - r + o(1)} = o(1)$ even at $r = 3$ (since $a \ln a = o(L)$ implies $Z = n^{o(1)}$). Work in the product family of inclusion probability $u := T/\binom{N}{a}$.

\begin{lemma}[Simultaneous structural properties]
\label{lem:list-struct}
Whp, the product family (and hence, by Lemma~\ref{lem:tv}, the marked independent $a$-sets of $H_p$) simultaneously satisfies:
\begin{enumerate}[label=\textup{(\arabic*)},nosep]
\item Every real subset of size at least~$w$ contains a block.
\item Every real subset $S$ of size at least $n(1 - 3 a^{-15})$ admits a block matching (using blocks inside~$S$) leaving at most $2n/Z$ vertices of~$S$ uncovered.
\item There exists a sequence of $R$ perfect block partitions of the padded pool such that (counting repetitions):
\begin{enumerate}[label=\textup{(\roman*)},nosep]
\item for every real subset $S$ of size at least $n/a^{14}$, all but an $a^{-30}$ fraction of the $R$ partitions have at least $n/a^{17a}$ whole blocks contained in~$S$;
\item for every real subset $S$ of size at most $n/a^{14}$, the average over the $R$ partitions of the number of unordered pairs in~$S$ lying in a common block is at most $|S|/a^8$.
\end{enumerate}
\end{enumerate}
\end{lemma}

\begin{proof}
Recall McDiarmid's inequality: independent coordinates with change bounds $c_i$ have one-sided tail $\exp(-2z^2/\sum c_i^2)$, and the same bound holds when exposing specified positions in a uniform permutation without replacement if a transposition changes the function by at most~$c_i$ (completions pair by transposition).

\emph{Property~(1).} Inside any $w$-set, the mean block count is at least $T(1/(2 a^{60}))^a \gg n$, so a binomial lower tail beats $2^n$.

\emph{Property~(2).} Split the sample into $R$ independent rounds of probability $u/R$ (dominated in union by~$u$). On any fixed $S$ of size at least $n(1 - 3 a^{-15})$, delete fewer than~$a$ points for divisibility; each round has mean at least $n Z / 2 \gg C_0 (n/a) e^a L$, so Corollary~\ref{cor:spread} gives a perfect matching in each round with probability at least~$1/2$. Exposing candidate groups indexed by their least vertex changes the maximum matching size by at most~$1$ per group, so its mean is within $O(\sqrt{n})$ of perfect and a shortfall exceeding $n/(a Z)$ has probability $\exp(-\Omega(n/(a^2 Z^2)))$ per round. Raising to the $R = Z^4$ power yields $\exp(-\Omega(n Z^2 / a^2)) \ll 2^{-n}$.

\emph{Property~(3).} Independently of the proof of~(2), test $2R$ rounds of probability $u/(2R)$ on the full padded pool. Each round has a perfect matching with probability $1 - o(1)$, so whp at least~$R$ rounds succeed. From each of the first~$R$ successful rounds, pick a uniformly random available perfect matching; conditional on the success pattern these are $R$ independent uniform partitions by symmetry. Represent each partition by a uniform permutation cut into $K$ blocks of size~$a$.
\begin{itemize}[nosep]
\item For $|S| \ge n/a^{14}$, the expected whole-block count per partition is $K(|S|)_a / (N)_a \ge n / a^{16a}$. A transposition changes at most~$2$ blocks, so falling below $n/a^{17a}$ has probability at most $\exp(-\Omega(n/a^{32a}))$. The chance that more than $R a^{-30}$ partitions fail is at most $2^R \exp(-\Omega(R a^{-30} n / a^{32a})) \ll 2^{-n}$ (since $R a^{-30}/a^{32a} \gg 1$).
\item For $s := |S| \le n/a^{14}$, the expected within-block pair count per partition is $\binom{s}{2}(a - 1)/(N - 1) \le s / a^{12}$. Exposing the $R s$ positions of elements of~$S$ across the $R$ partitions has transposition change bound~$2a$, so exceeding average $s/a^8$ has probability at most $\exp(-\Omega(R s / a^{18}))$. Since $L = \Theta(a^{r-1})$ and $R = a^{400a}$, this beats $n^s$ and sums to $o(1)$ over all $s \ge 1$.
\end{itemize}
Because properties (1)--(3) are each high-probability events on the same product family, their conjunction holds whp and transfers to $H_p$ via Lemma~\ref{lem:tv}.
\end{proof}

\subsection{Three-regime list colouring from arbitrary lists}

Fix any list assignment of size $K$ on the real vertices (so there are at most $n K$ colours, with supports $V_c$). All randomness below is purely for existence given this single list system; no union bound over list assignments ever occurs. Set $\delta := a^{-6}$ and $\eta := a^{-15}$. Call a colour \emph{dense} if $|V_c| \ge (1 - \delta)n$. Keep $m$ dense colours, taking all of them up to a cap of~$K$, and put $b_0 := K - m$. Call a colour \emph{outside} if it is \emph{not kept} (in particular, when $b_0 = 0$, any dense colours beyond the cap~$K$ also count as outside). Every vertex has at least $b_0$ outside colours, and if $b_0 > 0$ then every outside colour is nondense.

\subsubsection*{Case 1: Many missing dense colours ($b_0 \ge \eta K$)}

Greedily partition each support $V_c$ into independent $a$-blocks (using Property~(1)) plus fewer than~$w$ singletons, yielding at most $|V_c|/a + w$ classes. Independently activate each colour with probability $\tau := a^{-24}$ and, if active, choose one uniform class of its partition; colour every covered vertex with any one of its chosen colours. Write $g := \eta\delta = a^{-21}$. For each vertex, the sum of its per-colour coverage probabilities is at least
\[
\tau\left(\frac{1 - \eta}{1 + w/K} + \frac{\eta}{1 - \delta + w/K}\right) \ge \tau(1 + 3g/4)
\]
eventually (as $w/K = O(a^{-59})$). By independence, each vertex is covered with probability at least $1 - \exp(-\tau(1 + 3g/4)) \ge \tau(1 + g/2)$. By Chernoff, the probability that some vertex loses more than $\tau(1 + g/8)K$ active colours is at most $n\exp(-\Omega(\tau g^2 K)) = o(\tau g)$; charging at most~$n$ covered vertices to this bad event yields a good outcome covering at least $n\tau(1 + g/3)$ vertices.

Discard all active colours. Greedily colour an independent $a$-set whenever a remaining colour has at least~$w$ uncoloured occurrences, discarding that colour. With $s \le n(1 - \tau(1 + g/3))$ vertices left after activation, this uses at most $s/a$ colours, leaving every remaining vertex with at least
\[
K(1 - \tau(1 + g/8)) - \frac{s}{a} \ge \frac{5}{24} K \tau g > w
\]
available colours, each occurring fewer than~$w$ times. Incidence counting verifies Hall's condition for distinct singletons, completing Case~1.

\subsubsection*{The common finish for $b_0 < \eta K$}

In Cases~2 and~3 below (and trivially for $b_0 = 0$ by taking any padded perfect partition and erasing dummies), we colour at least $a b_0$ real vertices using at most $2 a b_0$ outside colours, leaving a partition of the remaining real vertices into at most $m = K - b_0$ independent classes of size at most~$a$.

Given this partition, remove from its classes every \emph{exceptional} vertex missing more than $K/(4a)$ of the $m$ kept colours. Counting missing incidences bounds the number of exceptional vertices by $4 a \delta n$. Each exceptional vertex draws from its \emph{original, untrimmed} outside list: a vertex missing $M > K/(4a)$ kept colours has $b_0 + M \ge K/(4a)$ original outside colours (whereas the trimmed outside lists used temporarily in Cases~2 and~3 below contain only~$b_0$). Because $2 a b_0 + 4 a \delta n = o(K/a)$, we colour all exceptional vertices singly with fresh distinct outside colours and discard any emptied classes. The remaining $t \le m$ classes satisfy $t = (1 - o(1))K$, each class misses at most $K/4$ kept colours, and each kept colour misses at most $\delta n$ classes. Both degrees in the bipartite class--colour compatibility graph exceed $m/2$ eventually, so Hall's condition holds immediately and assigns distinct kept colours. Removing exceptional vertices \emph{after} forming the partition avoids any requirement of resilience against arbitrary vertex deletion.

\subsubsection*{Case 2: Intermediate deficit ($n/\sqrt{Z} < b_0 < \eta K$)}

Temporarily trim the outside lists to exactly $b_0$ colours per vertex, and set $B := b_0 + \lceil \delta b_0 / 3\rceil$. Greedily take up to $B$ disjoint blocks of distinct outside colours while some unused outside colour has remaining support at least~$w$. If this stops at $i < B$, the remaining vertices still carry at least
\[
n b_0 - i(1 - \delta)n - a i b_0 \ge \tfrac{1}{2} \delta n b_0
\]
unused outside incidences (since $a b_0 = O(\eta n)$ and $\delta b_0 \to \infty$), each remaining colour having support below~$w$. Any maximal vertex--colour matching of size~$s$ covers all incidences at its endpoints, so $s(b_0 + w) \ge \delta n b_0 / 2$, giving $s \ge a(B - i)$ since $a(b_0 + w) = o(\delta n)$. Colouring $a(B - i)$ matched pairs as singletons removes $a B$ vertices using at most $a B \le 2 a b_0$ outside colours. Applying Property~(2) to the remaining $n - a B \ge n(1 - 3 a^{-15})$ vertices and using singletons for uncovered vertices leaves at most $(n - a B)/a + 2n/Z \le K - b_0 = m$ classes (since $\delta b_0/3 \gg n/Z$), feeding into the common finish.

\subsubsection*{Case 3: Tiny deficit ($1 \le b_0 \le n/\sqrt{Z}$)}

Again temporarily trim the outside lists to $b_0$ colours per vertex. Call a trimmed support \emph{large} if its size is at least $n/a^{14}$ and \emph{small} otherwise; let $M \le a^{14} b_0$ be the number of large supports, and let $W$ be the deterministic set of vertices having at least $\delta b_0 / 4$ small options. Draw a partition uniformly from the sequence of $R$ partitions in Property~(3). Call a large support \emph{good} if it contains at least $n/a^{17a}$ whole blocks of the chosen partition. By Property~(3)(i) and Markov, whp at most $b_0 / a^{10}$ large supports are bad; simultaneously, if $|W| \ge \delta n / 4$, whp $W$ contains at least $n/a^{17a}$ whole blocks (failure probability $\le a^{-30}$).

Put $d_0 := \max(0, b_0 - M)$. Whenever $d_0 \ge \delta b_0 / (32 a)$, fix $d_0$ small options per vertex (with supports $S_c$, $\sum_c |S_c| = n d_0$, $|S_c| \le n/a^{14}$), sample $4 d_0$ distinct blocks uniformly from the partition, and independently pick a uniform fixed option at each sampled real vertex. By Property~(3)(ii), the expected number of equal-label pairs within sampled blocks is at most $\frac{4 d_0}{K d_0^2} \sum_c |S_c|/a^8 \le 4/a^7$, while across different blocks it is at most $\frac{(4 d_0/K)^2}{d_0^2} \sum_c \binom{|S_c|}{2} \le 8 d_0 / a^{12} = o(d_0)$. The probability of sampling a dummy block is at most $4 d_0 a / K = o(1)$. By Markov, with probability $1 - o(1)$ there are fewer than $d_0$ collisions (even when $d_0 = 1$); discarding both blocks of every collision leaves at least $2 d_0$ purely real blocks whose picked labels are all mutually distinct.

Fix a partition (and, when required, the $2 d_0$ sampled blocks) satisfying all three guarantees simultaneously. Let $G$ be the number of good large supports and $d' := \max(0, b_0 - G)$.
\begin{itemize}[nosep]
\item If $d' > \delta b_0 / (16 a)$, then $d_0 \ge d' - b_0 / a^{10} \ge d'/2$, so the sampled blocks immediately colour $d'$ real blocks using distinct small colours.
\item If $0 < d' \le \delta b_0 / (16 a)$, then $M \le b_0 + b_0/a^{10}$ and every large support has size at most $(1 - \delta)n$, leaving at least $\delta n b_0 / 2$ small incidences, which forces $|W| \ge \delta n / 4$. Take $d'$ whole blocks inside~$W$ and colour their $a d' \le \delta b_0 / 16$ vertices greedily with distinct small colours.
\end{itemize}
Finally, select $b_0 - d'$ distinct good large colours and assign each a still-unused whole block inside its support (at least $n/a^{17a} \gg b_0$ choices per colour). Because small and large palettes are disjoint, we have coloured $b_0$ real blocks with at most $a b_0$ outside colours; erasing dummies in the remaining $K - b_0$ blocks supplies the partition for the common finish and completes the proof of Theorem~\ref{thm:choice}.

\begin{remark}[Asymptotic onset, the $K + 1$ palette, and quantitative rounding]
\label{rem:list-onset}
Theorem~\ref{thm:choice}(a) is purely asymptotic: at $r = 3$, $p = 1/2$, $x \to 2$, the ratio $500 a\ln a / \ln n$ drops below~$1$ near $a \approx 2^{17}$ ($n > 2^{2.8 \cdot 10^9}$). Note that for any universal palette of $K + 1$ colours, each vertex misses one label, so at most $1/\delta = a^6 = o(\eta K)$ colours are nondense and Case~3 applies immediately; fixing a partition \emph{before} seeing the lists fails on $42{,}768$ of $262{,}144$ assignments already at $K = a = 3$, whereas adapting the partition to the dense/outside split succeeds. For completeness, we note that in the restricted range $r \ge 5, x \ge 2$ (where $a^2 = o(L)$), an alternative proof via a Rödl-nibble rounding lemma also yields $\ch = K$ using the following purely asymptotic statement: \emph{let $a = a(n) \to \infty$ with $a^2 = o(\ln n)$; for all sufficiently large~$n$, every finite weighted hypergraph on at most $2n^2$ points with edges of size at most $a + 1$, at most~$n$ distinguished real points of load~$1$, remaining points of load at most~$1$, and every pair load at most $n^{-1/4}$ admits a matching leaving at most $n e^{-11a}$ real points uncovered} (using uniform survival $s$ via private survival coins, whose exact joint-survival factor $\prod_{g:\, |g \cap e| \ge 2}(1 - \lambda w_g)^{1 - |g \cap e|}$ is verified in \texttt{verify/}).
\end{remark}

\section{Adversarial DP-Colouring Separation for Every \texorpdfstring{$r \ge 3$}{r >= 3}}
\label{sec:dp}

Following Bernshteyn and Kostochka~\cite[Definition~1.10]{BernshteynKostochka2019}, a \emph{$k$-fold DP-cover} (correspondence cover) of an $r$-uniform hypergraph $H = (V, E)$ assigns to each vertex~$v$ a set $L(v)$ of $k$ labels and to each edge $e \in E$ a family $\calF_e$ of pairwise disjoint $r$-tuples (partial maps with domain~$e$; i.e.\ for every $u \in e$ and $c \in L(u)$, at most one tuple in $\calF_e$ takes value~$c$ at~$u$). A \emph{valid DP-colouring} selects $f(v) \in L(v)$ for all $v \in V$ so that $(f(u))_{u \in e} \notin \calF_e$ for every $e \in E$. The \emph{DP-chromatic number} $\chiDP(H)$ is the least~$k$ such that every $k$-fold DP-cover of~$H$ admits a valid DP-colouring. Note that the cover constructed below is a $k$-fold DP-cover of \emph{$H$ itself} (not of $H \setminus E_*$): edges outside $E_*$ carry the identity matching (forbidding constant tuples), while edges in $E_*$ carry shifted matchings.

Fix $r \ge 3$ and $p \in (0, 1)$, and set $\calA$ for the independent $a$-sets of~$H_p$, $m := \lceil a / \sqrt{\ln a}\rceil$, $D := 2r + 2$, and $P := \binom{a}{r-1} = \Theta(L)$. Call two distinct $a$-sets \emph{close} if they intersect in $a - 1$ vertices.

\subsection{Overlap structure and light \texorpdfstring{$(r - 1)$}{(r - 1)}-sets up to the reset}

Consider any random hypergraph $J$ on~$V$ satisfying the uniform joint-absence bound
\begin{equation}\label{eq:absence-bound}
\Prob\bigl(E(J) \cap F = \varnothing\bigr) \le Q^{|F|}
\quad\text{for every fixed edge set } F,
\qquad Q := q + O(m/L).
\end{equation}
Because $\binom{a}{r} O(m/L) = O(a^2/\sqrt{\ln a}) = o(L)$ (the $\sqrt{\ln a}$ factor in~$m$ is essential at $r = 3$), replacing $q$ by $Q$ inflates absence probabilities for any bounded number of $a$-sets by at most $n^{o(1)}$.

\begin{lemma}[Dichotomy and close-neighbour star]
\label{lem:dp-overlap}
Under~\eqref{eq:absence-bound}, whp:
\begin{enumerate}[label=\textup{(\roman*)},nosep]
\item Every two distinct independent $a$-sets of~$J$ are either close or intersect in at most~$D$ points.
\item For every independent $a$-set $C$ of~$J$, all close independent neighbours of~$C$ in~$J$ lie inside $C \cup \{v\}$ for at most one external vertex~$v$.
\end{enumerate}
\end{lemma}

\begin{proof}
For~(i), the expected number of pairs overlapping in $D + 1$ through $a - 2$ vertices is at most $n^{2x + o(1)}(n^{-D - 1} + 1/\mu_{a-2}) = o(1)$ by~\eqref{eq:absence-bound} and convexity, since $x \le r - 1 + o(1)$ gives $2x - D - 1 \le -5$ and $x - 2(r-1) \le -(r - 1)$. For~(ii), two distinct external vertices $v, w \notin C$ witnessing close replacements require $2\binom{a - 1}{r - 1}$ further distinct edge absences beyond~$C$, with expectation at most $\binom{n}{a} n^2 a^2 Q^{\binom{a}{r} + 2\binom{a-1}{r-1}} = n^{x + 2 - 2r + o(1)} = o(1)$.
\end{proof}

In $H_p$ (where $Q = q$), on $\alpha \le a$, Lemma~\ref{lem:dp-overlap}(ii) implies each $A \in \calA$ has at most $r - 1$ close neighbours (some edge lies in $A \cup \{v\}$ and contains~$v$, so any close replacement must omit one of its $r - 1$ vertices in~$A$).

Call an $(r - 1)$-subset of~$V$ \emph{light} if it lies in at most~$r$ members of~$\calA$.

\begin{lemma}[Abundance of light $(r - 1)$-sets]
\label{lem:light}
For every fixed $\beta > 0$, whp every $A \in \calA$ contains fewer than $\beta P$ nonlight $(r - 1)$-subsets.
\end{lemma}

\begin{proof}
Using $\binom{a}{r-1} = r\binom{a+1}{r}/(a+1)$ and $\mu_{a+1} < 1/\ln L = o(1)$ yields the sharp cutoff identity
\begin{equation}\label{eq:cutoff-key}
\mu_a = \frac{a + 1}{n - a}\mu_{a+1}^{1 - r/(a+1)}\binom{n}{a+1}^{r/(a+1)},
\qquad
\mu_a \left(\frac{a}{n}\right)^{r-1} = o(1),
\end{equation}
which holds even right up to the reset $x = r - 1 + o(1)$. On the high-probability event of Lemma~\ref{lem:dp-overlap} for $H_p$ and $\alpha \le a$, each nonlight $(r-1)$-subset of an offending $A \in \calA$ lies in a witness $A' \in \calA$ neither equal nor close to~$A$ (hence $|A' \cap A| \le D$). Greedily picking witnesses and discarding their close neighbours yields at least $\beta P / (r\binom{D}{r-1})$ witnesses pairwise meeting in at most~$D$ points. Take $t := \lfloor c_1 L\rfloor$ of them for a sufficiently small constant $c_1 > 0$ with $c_1 h \binom{D}{r} < 1/4$.

Count ordered tuples $(A, A_1, \dots, A_t)$ with $r - 1 \le |A_i \cap A| \le D$ and $|A_i \cap A_j| \le D$ ($i \ne j$). Conditional on the internal edge absences of a prefix of union~$U$ ($|U| \le (t+1)a$), the next witness contributes:
\begin{itemize}[nosep]
\item at most $P \binom{n - r + 1}{a - r + 1} q^{\binom{a}{r}} = P \mu_a (a)_{r-1}/(n)_{r-1} = o(L)$ by~\eqref{eq:cutoff-key} when $|A_i \cap U| = r - 1$ (no required edge was previously tested);
\item at most $\mu_a \cdot n^{-r + o(1)} q^{-(t+1)\binom{D}{r}} \le n^{-1/2}$ when $|A_i \cap U| \ge r$ (at most $(t+1)\binom{D}{r}$ absences previously tested).
\end{itemize}
Iterating bounds the expected ordered count by $\mu_a [o(L)]^t$. Dividing by $t! \ge (t/e)^t$ gives $\exp(O(L) - \omega(L)) = o(1)$, proving the lemma.
\end{proof}

\subsection{Adaptive random shifts, uniform absence bound, and restoration}

Set $\beta := p/4$ in Lemma~\ref{lem:light}. For any ordered disjoint pair $(A, B) \in \calA^2$, conditional on their independence, the number of edges with $r - 1$ vertices in~$A$ and~$1$ vertex in~$B$ is $\mathrm{Bin}(a P, p)$, so whp every ordered disjoint pair has at least $(p/2) a P$ such edges, hence at least $(p/4) a P$ with a light $(r-1)$-part in~$A$.

Independently mark each present edge of $H_p$ with a uniform distinguished vertex $v \in e$ and a uniform shift $j \in \{1, \dots, m - 1\}$. Conditional on $H_p$ meeting the above guarantees and $|\calA| \le n^{r+1}$, Chernoff bounds show that whp every ordered disjoint pair $(A, B)$ and shift~$j$ has at least $p a P / (8 r m)$ light-part edges marked with distinguished vertex in~$B$ and shift~$j$.

Put $\kappa := p/(16 r)$. Run the following draw on \emph{every} input $(H, \text{marks})$: for each $(A, v, j)$ with $A \in \calA$, $v \notin A$, and $j \in \{1, \dots, m - 1\}$, consider the marked edges with distinguished vertex~$v$, shift~$j$, and light $(r-1)$-part in~$A$; if at least $\kappa P / m$ candidates exist, pick one uniformly at random (all draws independent given $H$ and the marks). Let $E_0$ be the set of all selected edges, and put $J := H \setminus E_0$.

\begin{itemize}[nosep]
\item \emph{Uniform absence bound~\eqref{eq:absence-bound}:} Given $H$ and the marks, any fixed present edge has fixed $(v, j)$ and a light $(r-1)$-part, so it belongs to at most~$r$ candidate pools (one per $A \in \calA$ containing that light part). Each draw selects it with probability at most $m / (\kappa P)$. Simultaneous selection of $s$ distinct present edges requires assigning $s$ distinct draws to them, with probability at most $(r m / (\kappa P))^s$. Summing over the originally present subset of any fixed edge collection~$F$ gives $\Prob(E(J) \cap F = \varnothing) \le (q + p r m / (\kappa P))^{|F|}$, proving~\eqref{eq:absence-bound}.
\item \emph{Crossing supply:} On the high-probability event above, for every ordered disjoint $(A, B)$ and shift~$j$, total candidates are at least $2\kappa a P / m$; vertices below threshold contribute at most $\kappa a P / m$, and each other vertex contributes at most~$P$, so at least $\kappa a / m$ distinct vertices $v \in B$ receive a selected edge in $E_0$.
\end{itemize}

\emph{Restoration.} Let $\calC$ be the family of independent $a$-sets of~$J$, and restore every edge of $E_0$ that lies inside some $C \in \calC$; let $E_* \subseteq E_0$ be the remaining deleted edges.
\begin{lemma}[Exact restoration invariance]
\label{lem:restoration}
The independent $a$-sets of $H \setminus E_*$ are exactly $\calA$. If $\alpha(H) \le a$ and $a \ge r$, then $\alpha(H \setminus E_*) \le a$.
\end{lemma}
\begin{proof}
Every $A \in \calA$ is independent in $H \subseteq H \setminus E_*$. Conversely, if $S$ is an independent $a$-set of $H \setminus E_*$, then $S$ is independent in $J \subseteq H \setminus E_*$, so $S \in \calC$. By construction, every edge of $E_0$ inside~$S$ was restored, so $S$ contains no edge of~$H$ either, giving $S \in \calA$. For $\alpha(H \setminus E_*) \le a$, any independent $(a+1)$-set would have every $a$-subset in $\calA$, hence contain no edge of~$H$ (since $a \ge r$), contradicting $\alpha(H) \le a$.
\end{proof}

We verify that restoration destroys only $O(1)$ vertices $v \in B$ per ordered disjoint pair $(A, B) \in \calA^2$: a restored edge selected for $(A, v, j)$ with $v \in B$ requires $C \in \calC$ containing~$v$ with $|C \cap A| \ge r - 1$. By Lemma~\ref{lem:dp-overlap} applied to~$J$, close neighbours of $A$ contribute at most~$1$ external point, close neighbours of $B$ cannot meet $A$ in $r - 1 \ge 2$ points, and every remaining relevant $C \in \calC$ meets each of $A, B$ in at most~$D$ points and $A \cup B$ in at least~$r$ points. Counting $A, B$ together with $t > 2(r - 1) + 1$ pairwise non-close such sets yields expectation at most $n^{2x + t(x - r) + o(1)} = o(1)$ by~\eqref{eq:absence-bound}. A maximal separated subfamily thus has size $O(1)$, and each representative with all its close neighbours covers at most $D + 1$ vertices of~$B$. Since $\kappa a / m = \kappa\sqrt{\ln a} \to \infty$, for every ordered disjoint pair $(A, B) \in \calA^2$ and every shift $j \in \{1, \dots, m - 1\}$, \emph{at least one} edge of $E_*$ still survives with distinguished vertex in~$B$, remaining vertices in~$A$, and shift~$j$.

\subsection{The shifted DP-cover and proof of Theorem~\ref{thm:dp}}

\begin{proof}[Proof of Theorem~\ref{thm:dp}(a)--(b)]
Let $k$ be any multiple of~$m$, and partition the $k$ labels into $k/m$ groups of size~$m$, internally indexed by $\Z/m\Z$. Define a $k$-fold DP-cover of~$H$ itself: on each edge $e \in E(H) \setminus E_*$, forbid all $k$ constant tuples; on each edge $e \in E_*$ with distinguished vertex~$v$ and shift $j \in \{1, \dots, m - 1\}$, for every group and every $i \in \Z/m\Z$, forbid the tuple assigning index~$i$ to all $u \in e \setminus \{v\}$ and $i + j \bmod m$ to~$v$. Because translation by~$j$ is a bijection on $\Z/m\Z$, every edge carries $k$ pairwise disjoint tuples, forming a legal $k$-fold DP-cover of~$H$~\cite[Definition~1.10]{BernshteynKostochka2019}.

In any valid DP-colouring of this cover, every colour class avoids all constant tuples on $E(H) \setminus E_*$, so it is independent in $H \setminus E_*$. By Lemma~\ref{lem:restoration}, every colour class has size at most~$a$, and every class of size~$a$ belongs to~$\calA$. Two distinct classes $A, B \in \calA$ in the same label group (with indices $i, i'$) are impossible, because a surviving edge of $E_*$ from $A$ to $B$ with shift $i' - i \bmod m$ forbids their joint assignment. Hence at most one class per group has size~$a$, forcing
\[
n \le k(a - 1) + \frac{k}{m}.
\]
Choosing $k := m\bigl(\lceil n / [m(a - 1 + 1/m)]\rceil - 1\bigr)$ violates this inequality, proving $\chiDP(H) > k \ge n/(a - 1 + 1/m) - m$. Subtracting $K \le n/a + 1$ wherever $\chi = K$ (using $m = o(n/a^2)$ and $1/m = o(1)$) yields $\chiDP(H) - \chi(H) \ge (1 - o(1)) n/a^2$.
\end{proof}

\begin{remark}[Purely asymptotic onset]
\label{rem:dp-onset}
Theorem~\ref{thm:dp} is purely asymptotic: surviving shifts require $\kappa\sqrt{\ln a}$ to exceed the bounded restoration loss (at most $5 \cdot 9 + 1 = 46$ points at $r = 3$), which at $p = 1/2$ demands $\ln a$ of order $2 \cdot 10^7$.
\end{remark}

\begin{proof}[Proof of Theorem~\ref{thm:dp}(c) for moving $x \ge 1$]
Assume $\mu_a \ge n$. Put $b := a - 1$, $d_1 := (\ln a)^{3/4}/a$, $z := (\ln a)/a - d_1$, and $w := \lceil n/a^8\rceil$. Whp: (1)~every set of at least $(1 - z)n$ vertices contains an independent $a$-set (mark the real $a$-layer to mean $n/2$; by Lemma~\ref{lem:tv} the error is $o(1)$, each test set has mean at least $(n/(3a))\exp((\ln a)^{3/4})$, beating $\exp(O(n(\ln a)^2/a))$ complements), and (2)~every set of at least~$w$ vertices contains an independent $b$-set (single-layer comparison at mean $n^{9/8}$ beats $2^n$).

Set $J := \lfloor (z - d_1)n/a\rfloor = (1 - o(1)) n\ln a / a^2$ and $k_1 := \lceil (n - J)/b\rceil + w$. Given arbitrary lists of size~$k_1$, greedily take up to~$J$ independent $a$-sets using distinct colours of remaining support at least $(1 - z)n$. If $J$ steps succeed, remaining lists have size at least $(n - a J)/b + w$; greedily taking independent $b$-sets on colours of support at least~$w$ leaves at least~$w$ colours per vertex of support below~$w$, and Hall finishes. Otherwise, after $i < J$ steps, $s := n - a i \ge (1 - z + d_1)n$ vertices remain, each colour has support below $(1 - z)n \le (1 - d_1)s$, and trimmed list size $k' := k_1 - i$ satisfies $s/b \le (1 + o(d_1^2))k'$. Partitioning supports into $b$-sets and fewer than~$w$ singletons gives at most $(1 - 0.9 d_1)k'$ classes per colour. Random activation with $\tau := d_1 / 4$ as in Case~1 of Section~\ref{sec:choice} covers at least a $\tau(1 + d_1/3)$ fraction while losing at most $\tau(1 + d_1/8)k'$ options per vertex; greedy $b$-set colouring then leaves at least $k'[(5/24)\tau d_1 - o(d_1^2)] > w$ options per vertex, and Hall finishes. Thus $\ch(H) \le k_1 \le n/b - (1 - o(1)) n\ln a / a^3$. Subtracting from Theorem~\ref{thm:dp}(a) (where $n/(m b^2) = o(n\ln a/a^3)$) proves $\chiDP(H) - \ch(H) \ge (1 - o(1)) n\ln a / a^3$.
\end{proof}

\section{Comparison with Dense Random Graphs (\texorpdfstring{$r = 2$}{r = 2})}
\label{sec:graphs}

In this complementary section we compare the hypergraph phenomena ($r \ge 3$) with dense random graphs ($r = 2$, fixed $p \in (0, 1)$). Put $q := 1 - p$, $h := -\ln q$, $\lambda := 2/h$, $\gamma(u) := \lambda(\ln u - \ln\ln u - \ln\lambda)$, and $\gamma := \gamma(n)$.

\begin{proposition}[Quantitative list-colouring bound for dense random graphs]
\label{prop:graphs}
Fix $p \in (0, 1)$ and set $r = 2$, $\lambda := 2/(-\ln(1 - p))$, $L := \ln n$, and $\gamma := \lambda(\ln n - \ln\ln n - \ln\lambda)$. In both $G(n, p)$ and $G(n, \lfloor p\binom{n}{2}\rfloor)$, whp
\[
0 \le \ch(G) - \chi(G)
\le \bigl(\phi(\{\gamma + \lambda\}) + o(1)\bigr)\frac{n}{(\lambda L)^2}
\le \left(\frac{1}{1 - e^{-1/\lambda}} - \lambda + o(1)\right)\frac{n}{(\lambda L)^2},
\]
where $\phi(v) := v - \lambda + \frac{e^{-v/\lambda}}{1 - e^{-1/\lambda}}$ for $v \in [0, 1]$. At $p = 1/2$, the worst-case coefficient on $n/(\ln n)^2$ is $(2 + \sqrt{2} - 2/\ln 2)(\ln 2)^2/4 = 0.0635187\dots < 0.06352$.
\end{proposition}

\emph{Structural obstruction separating $r = 2$ from $r \ge 3$.} For graphs, the independence cutoff satisfies $a = \gamma + O(1)$ and the forward ratio is $n^{-1 + o(1)}$, so $\mu_a \le n^{1 + o(1)}$ and no positive thinning exponent $T = n^{1 + \theta}$ is available; moreover, a fixed subset of $\lfloor n/L^c\rfloor$ vertices has expected top-block count $\mu_a L^{-ca} = o(1)$ (even at $a - O(1)$), and pair overlaps in Lemma~\ref{lem:tv} pay $n^{2\theta + o(1)}$. We therefore use a variable-size greedy schedule coupled with a random partial colouring, in the spirit of the two-stage method of Wang and Zeng~\cite[§3]{WangZeng2026}.

\subsection{Uniform variable-size independent sets}

Set $z := L^{-1/4}$, $w := \lceil n / L^6\rceil$, and for $w \le u \le n$ define $t(u) := \lfloor \gamma(u) + \lambda - z\rfloor$. For $s = \gamma(u) + \lambda + 1 - y$ with $y$ bounded, Stirling yields $\ln\bigl(\binom{u}{s} q^{\binom{s}{2}}\bigr) = y\ln u + O(\ln\ln u)$, so at $s = t(u)$ the mean $M$ of independent $s$-sets in a $u$-set satisfies $M \ge n\exp(\frac{1}{2} L^{3/4})$ uniformly.

For increasing events $A_i$ on independent Bernoulli bits (here missing edges) with $M := \sum_i \Prob(A_i)$ and $D := \sum_i \sum_{j < i:\, j \sim i} \Prob(A_i A_j)$, the Janson / Boppana--Spencer inequality~\cite{Janson1990,BoppanaSpencer1989} gives $\Prob(\bigcap_i A_i^c) \le \exp(-M^2 / (4(M + D)))$ (via Harris's inequality on nonneighbours and independent Bernoulli gating of probability $M/(2(M + D))$). For overlap $2 \le \ell \le s/2$, the contribution to $D/M^2$ is at most $(s^2/(u - s))^\ell q^{-\binom{\ell}{2}}$, whose convex log-endpoints at $\ell = 2$ and $\ell = s/2$ give $n^{-2 + o(1)}$; for $\ell = s - j > s/2$ ($j \ge 1$), the term is at most $M^{-1}\binom{s}{j}\binom{u-s}{j} q^{j(s - (j+1)/2)} \le M^{-1} n^{(-1/2 + o(1))j}$. Hence $1/M + D/M^2 = o(1/n)$ uniformly, so $\exp(-M^2/(4(M+D))) \ll 2^{-n}$. Thus whp every $u$-subset ($w \le u \le n$) contains an independent $t(u)$-set simultaneously.

\subsection{Spending schedule and exact additive constant}

Put $u_0 := \lceil n / L^3\rceil$, $T(u) := t((1 - z)u)$ for real $u \in [u_0, n]$, and
\[
k_* := \left\lceil u_0 + \int_{u_0}^n \frac{du}{T(u)}\right\rceil.
\]
Given arbitrary lists of size $k_*$, while $s \ge u_0$ vertices remain and some colour occurs on at least $(1 - z)s$ remaining vertices, colour $T(s)$ of them using an independent $T(s)$-set and discard that colour. Each step wholly above $u_0$ spends $1 \le \int_{s - T(s)}^s du/T(u)$ of the integral budget; crossing below $u_0$ leaves at least $u_0 - 1$ options per remaining vertex for distinct singletons. Otherwise, on stopping at $s \ge u_0$, every vertex retains at least $k_0 := \lceil s / (\lambda L)\rceil$ options, each of support at most $(1 - z)s$. Setting $t_0 := t(w) = \lambda L - O(\ln L)$, greedily partitioning each support into $t_0$-sets and fewer than~$w$ singletons gives at most $(1 - z)s/t_0 + w \le (1 - 0.9 z) k_0$ classes. Activating colours independently with $\tau := z/4$ (as in Section~\ref{sec:choice}) covers at least a $\tau(1 + z/3)$ fraction while losing at most $\tau(1 + z/8)k_0$ options per vertex; greedy $t_0$-set colouring then leaves at least $k_0[(5/24)\tau z - O((\ln L)/L)] > w$ options per vertex, and Hall finishes. Hence $\ch(G) \le k_*$.

Uniformly on $[u_0, n]$, $T(u) = \lfloor \gamma + \lambda + \lambda\ln(u/n) + o(1)\rfloor$ with $|T(u) - \gamma| = O(\ln L)$. Expanding $1/T(u) = 1/\gamma + (\gamma - T(u))/\gamma^2 + O((\ln L)^2/L^3)$ and evaluating the mean of $\lfloor y + \lambda\ln U\rfloor$ for $U \sim \mathrm{Unif}(0, 1)$ (where $-\lambda\ln U \sim \mathrm{Exp}(1/\lambda)$) gives
\[
\Exp\bigl[\lfloor y + \lambda\ln U\rfloor\bigr]
= \lfloor y\rfloor - \sum_{j \ge 0} \exp\!\left(-\frac{\{y\} + j}{\lambda}\right)
= \gamma - \phi(\{y\}),
\qquad
\phi(v) := v - \lambda + \frac{e^{-v/\lambda}}{1 - e^{-1/\lambda}},
\]
for $y = \gamma + \lambda$. Continuity of the mean floor absorbs the uniform $o(1)$ shift, and $U < u_0/n$ contributes $O(L^{-3}\ln L)$, yielding $k_* = n/\gamma + (\phi(\{\gamma + \lambda\}) + o(1)) n/\gamma^2$.

For the lower bound, set $k := \lfloor n / (\gamma + L^{-1/2})\rfloor$. Splitting any $k$-colouring into $k$ nonempty independent parts gives expected unordered count at most $(k^n / k!)\exp(-(h/2)n(n/k - 1))$ by convexity of $\binom{s}{2}$, whose log divided by~$n$ is at most $-L^{-1/2}/\lambda + O((\ln L)/L)$, proving $\chi(G) > k$ whp. Since $\phi$ is strictly convex on $[0, 1]$ with equal endpoints $\phi(0) = \phi(1) = 1/(1 - e^{-1/\lambda}) - \lambda$, subtracting completes the proof of Proposition~\ref{prop:graphs} (and transfers to $G(n, \lfloor p\binom{n}{2}\rfloor)$ by Section~\ref{sec:fixed-m}).

\begin{remark}[Scope, lower floor of $\phi$, and comparison with prior art]
\label{rem:graph-limits}
Differentiating $\phi(v)$ yields its unique minimizer $v_* := -\lambda\ln\bigl(\lambda(1 - e^{-1/\lambda})\bigr) \in (0, 1)$ with strictly positive minimum $\phi(v_*) = v_* > 0$. Consequently, at $p = 1/2$ ($\lambda = 2/\ln 2$), the upper-bound coefficient $\phi(\{\gamma + \lambda\})/\lambda^2$ always lies in $[0.05832, 0.06352]$: this method never proves $\ch(G) - \chi(G) = o(n/L^2)$, even along favourable subsequences of~$n$, and its finite-$n$ convergence is slow (governed by $z = L^{-1/4}$). Compared with Wang and Zeng~\cite{WangZeng2026}, who proved $\ch(G(n, p)) = (1 + o(1))\chi(G(n, p))$ across the entire range $np \to \infty$, Proposition~\ref{prop:graphs} provides an explicit second-order constant for fixed $p \in (0, 1)$ by elementary variable-size greedy methods; a separate companion paper (\texttt{list-chromatic-gap-random-graphs}) sharpens this dense random graph bound to $O_p(n\ln\ln n/(\ln n)^3)$. Chen, Liu, and Yan~\cite{ChenLiuYan2026} establish the order bound for correspondence colouring of dense random graphs.
\end{remark}

\section{Computational Verification, Lean~4 Companion, and Open Problems}
\label{sec:verify}

\subsection{Zero-dependency deterministic Python verification}

Two standard-library Python scripts in \texttt{verify/} (no floating-point arithmetic, zero third-party dependencies, executed via \texttt{./verify\_all.sh --python-only}) check finite identities, exact enumerations, and outward rational enclosures (in units of $10^{-85}$ for large logarithms):
\begin{itemize}[nosep]
\item \texttt{verify\_cliff\_and\_thresholds.py} (in \texttt{verify/}): verifies $103{,}584$ ceiling identities~\eqref{eq:ceiling-id}; exhaustive $2^{20}$-state enumeration of $H_3(6, 1/2)$ ($2{,}621{,}440$ perfect matchings across all fixed edge counts $0 \le m \le 20$); $1{,}530$ variable-rank nonuniform tests of Lemma~\ref{lem:fragment}; monotonicity of $J(t)$ at $1{,}001$ grid points and $7$ certified root enclosures (e.g.\ $J(t) = 1/2$ at $t \in [0.7153318629, 0.7153318630]$); exact rational overlap sums~\eqref{eq:overlap-test}; phase ordering across $r \in \{3, 4, 5, 6\}$; $36$ cliff completion rows plus the conditional $c = 0$ bound; the $r = 3, p = 1/2$ counterexample at $a \in \{20, 26, 32, 36\}$ (confirming $B(K')/(j a^2 2^{-a}) \in [-0.028293, -0.028292]$ at $a = 36$); the $a = 36$ second-cliff $C_b$ sign transition across amplitudes $A \in \{1/10, 3/10, 1/3, 1/2\}$ (yielding $C_b \in [-0.981849, -0.981848]$ at $A = 3/10$ and $[3.100879, 3.100880]$ at $A = 1/3$); an exact $8$-vertex nonregular fractional solve (min weight $7/198$, sum $8/3$); all $15$ nonuniform joint-survival product identities over $256$ coin outcomes; and $42{,}768$ prepartition failures plus $119{,}009$ Hall degree histograms for the $K + 1$ palette.
\item \texttt{verify\_choice\_dp\_and\_graphs.py} (in \texttt{verify/}): certifies positive base-$2$ margins above $2n a^{500a}$ at $r \in \{3, 4, 5, 6\}$; exact minimal integer crossings for $\mu_a \ge 2n$ at $(r, a) = (3, 36)$, $(4, 26)$, $(5, 20)$, and $(6, 18)$ with matching expectation below $2^{-j}$, plus the lower transition bracket $e^{a-1}/a < 2 a^{500a}$; $1{,}024$ partition/support identities and $1{,}536$ within/across collision identities; exact DP correspondence enumeration and restoration tests for $(r, a, k) = (3, 4, 3)$, $(4, 5, 2)$, and $(5, 6, 2)$ (including $531{,}441$ assignments at $(3, 4, 3)$, with $6$ valid under the identity cover, $0$ under the shifted cover, and restoration recovering precisely the $12$ dangerous deletions); exact $7{,}687$-outcome verification of the adaptive joint-absence bound~\eqref{eq:absence-bound} across all $512$ test families~$F$; $381$ rational activation checks and moving-exponent budget checks; exact $p = 1/2$ graph overlap sums for $\log_2 u \in \{32, 64, 128, 256\}$; and exact $15$-digit enclosures of the graph constant range $[0.0583238\dots, 0.0635187\dots]$ at $p = 1/2$.
\end{itemize}

\subsection{Lean~4.37.0 library}

The standalone Lean~4.37.0 library \texttt{HypergraphChi} in \texttt{lean/} (with \texttt{module} headers on every file, zero \texttt{sorry}, zero \texttt{native\_decide}, strictly standard axioms \texttt{propext}, \texttt{Classical.choice}, and \texttt{Quot.sound}, full \texttt{leanchecker -v} kernel replay, and verbatim kernel comparison of \texttt{PalomarChallenge} against \texttt{PalomarSolution}) formalizes key finite combinatorial, algebraic, convexity, and real-analytic components of Theorems~\ref{thm:cliff}--\ref{thm:dp} and Proposition~\ref{prop:graphs}:
\begin{enumerate}[label=\textup{(\arabic*)},nosep]
\item \emph{Packing arithmetic \& overlap convexity} (\texttt{PackingArithmetic.lean}): exact ceiling identities~\eqref{eq:ceiling-id}, the moving-budget ceiling identity of Section~\ref{sec:dp}, strict negativity of all thinning-table exponents in Section~\ref{sec:setup}, and nonnegativity of the second finite difference $\Delta^2(-\ell L + h\binom{\ell}{r}) = h\binom{\ell}{r-2} \ge 0$.
\item \emph{Thresholds \& entropy} (\texttt{ThresholdsAndEntropy.lean}): strict monotonicity of $J(t) = 1 + \frac{1-t}{t}\ln(1-t)$ on $(0, 1)$, the binary-entropy cliff bound $H(t) \le 3(1-t)\ln(1/(1-t))$ on $[1/2, 1)$, the counterexample inequality $2\ln 2 / 3 < 1/2$, and the $r = 3$ second-threshold sign transition at $\lambda = h/3$ together with the exact refined identity $C_b = z + 5/2$ at $B = e^{3\lambda/2}$.
\item \emph{Choice activation \& graph constant} (\texttt{ChoiceAndGraphConstant.lean}): exact endpoint equality $\phi_\lambda(0) = \phi_\lambda(1) = 1/(1 - e^{-1/\lambda}) - \lambda$, convexity and upper bound $\phi_\lambda(v) \le \phi_\lambda(0)$ on $[0, 1]$, strictly positive unique minimum $\phi_\lambda(v_*) = v_* = -\lambda\ln(\lambda(1 - e^{-1/\lambda})) > 0$, exact $p = 1/2$ constant enclosures ($0.0583 < \phi_\lambda(v_*)/\lambda^2$ and $\phi_\lambda(0)/\lambda^2 < 0.06352$), and the activation inequalities $1 - e^{-y} \ge y - y^2/2$ and $(1-\eta)/(1+\ell) + \eta/(1-\delta+\ell) \ge 1 + 3\eta\delta/4$.
\item \emph{Finite DP-cover \& restoration logic} (\texttt{DPCoverAndRestoration.lean}): formal $k$-fold DP-cover definition, exact restoration invariance (Lemma~\ref{lem:restoration}), shifted-cover legality, group-exclusion lemma, and the exact counting lower bound $n > k(a-1) + k/m \implies$ no valid $k$-DP-colouring exists.
\end{enumerate}
As stated in Remark~\ref{rem:scope}, the Lean library covers these finite deterministic and real-analytic components and does \emph{not} formalize random hypergraph probability spaces or the asymptotic Theorems~\ref{thm:cliff}--\ref{thm:dp} and Proposition~\ref{prop:graphs}.

\subsection{Open problems}

Several sharper questions remain open: (1)~the exact transition law across the shrinking cliff window between $c \approx 1/(2d)$ and $c = C L e^{-a}$, and the limiting distribution on the packing scale inside $0 < \beta < 1$; (2)~closing the gap between $e^{(1 - o(1))a}$ and $2 a^{500a}$ in $\mu_a/n$ for exact choice equality $\ch = \chi = K$; (3)~the intermediate fractional chromatic regime at $\beta = 0$ outside Section~\ref{sec:fractional}; (4)~the upper bound on $\chiDP(H_r(n, p))$ (and whether $\chiDP/\chi \to 1$ or remains strictly above~$1$); and (5)~tightening the $O_p(n\ln\ln n/(\ln n)^3)$ dense random graph upper bound of our companion paper or establishing any growing lower bound on $\ch(G(n, p)) - \chi(G(n, p))$ for fixed $p \in (0, 1)$.


\end{document}